\documentclass[11pt,a4paper]{amsart}
\usepackage[textwidth=16.7cm,textheight=23cm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{amsmath,amsthm,amssymb,amsfonts,mathtools}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\supp}{supp}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother

\title[An inverse source problem for the normalized $p$-Laplacian equation]
{An inverse source problem for the normalized $p$-Laplacian equation: uniqueness and optimal logarithmic stability}
\author[J. Wang]{Jiangwen Wang}
\author[Y. Yin]{Yunwen Yin$^*$}
\address{School of Mathematics, Southeast University, Nanjing 211189, P.R. China}
\email{\url{jiangwen\_wang@seu.edu.cn}}
\email{\url{yunwenyin@seu.edu.cn}}
\thanks{*corresponding author. These authors contributed equally and are listed in alphabetical order.}

\date{\today}
\subjclass[2020]{Primary 35R30; Secondary 35J92, 35J62}
\keywords{Inverse source problem, normalized $p$-Laplacian, large boundary values, moment reconstruction, optimal logarithmic stability}

\hypersetup{pdftitle={An inverse source problem for the normalized p-Laplacian},pdfauthor={Jiangwen Wang and Yunwen Yin}}

\begin{document}
\raggedbottom
\allowdisplaybreaks[2]

\begin{abstract}
In this paper, we study the inverse source problem for the normalized $p$-Laplace equation
\[
-\Delta_p^{\mathrm{N}} u = f \quad \text{in } \Omega,
\]
where $1<p<\infty$, $p\neq 2$, and $f\in C^\alpha(\overline{\Omega};\mathbb R)$ for some $0<\alpha<1$.
Using large affine boundary values and polynomial moment identities, we first recover the source from limiting normal derivative data along any infinite family of distinct unoriented directions. Second, angular Fourier inversion yields logarithmic stability under full-direction measurements, together with a finite-amplitude stability estimate. Finally, we establish optimality of this logarithmic rate for the limiting data by constructing sources with vanishing low-order moments and exponentially small measurements, uniformly in direction. To our knowledge, these results on recovery and stability appear to be the first of their kind for the normalized $p$-Laplace equation.
\end{abstract}

\maketitle

\section{Introduction}
We are concerned with an inverse source problem for the normalized $ p $-Laplacian equation
\begin{equation}\label{eq:problem}
 \begin{cases}
 -\Delta_p^{\mathrm{N}} u=f&\text{in }\Omega,       \\
 u=\varphi&\text{on }\partial\Omega,
 \end{cases}
\end{equation}
where $\Omega \subset\R^n$, $n\ge2$, is a bounded domain and $ 1<p<\infty $. The normalized $p$-Laplacian is defined by
\begin{equation*}
 \Delta_p^{\mathrm{N}} u
 =\Delta u+(p-2)\frac{D^2u\,Du\cdot Du}{|Du|^2}
 =|Du|^{2-p}\operatorname{div}(|Du|^{p-2}Du)
\end{equation*}
for $ Du \neq 0 $. At critical points, the equation is understood in the viscosity sense (see Definition~\ref{Sec2:def1}).

\vspace{1mm}

This operator is closely related to stochastic tug-of-war games \cite{BG15, MPR10, PS08} and problems in image processing \cite{Do11}. Interior H\"older regularity of the gradients of viscosity solutions to this equation was studied by Attouchi et al.~\cite{APR17} using an improvement-of-flatness approach. On a smooth domain, the homogeneous Dirichlet problem has a unique continuous viscosity solution for each continuous boundary value~\cite{PS08}. For the inhomogeneous equation, comparison and uniqueness are known when the source $ f$ is strictly positive or strictly negative~\cite{KMP12}. For further results, we refer to \cite{AR18, BM20, ASU26, AS26} and the references therein. It should be noted that $ \Delta_p^{\mathrm{N}} u $ is, in general, discontinuous on the set $ \{ Du=0 \} $, and therefore results for fully nonlinear equations cannot be applied directly to the operator $ \Delta_p^{\mathrm{N}} u $.

\vspace{1mm}

In this article, we study the recovery of the source $f$ from boundary measurements.
For a unit vector $e$, we prescribe $u=R e\cdot x$ on
$\partial\Omega$ and measure $\partial_\nu u$, where $R$ is large.
We subtract the known affine contribution $R(e\cdot\nu)$ and
consider the limit as $R\to\infty$. The resulting data from one
direction do not determine $f$. Our main result shows that, for
$p\ne2$, these limiting data determine $f$ uniquely if measurements
are taken in any infinite family of distinct directions, with
$e$ and $-e$ regarded as the same direction.

\subsection{Main results}

Throughout the paper, let $\Omega\subset\R^n$, $n\ge2$, be a bounded
domain with $C^{2,\alpha}$ boundary, where $0<\alpha<1$.
We assume that $\Omega$ and $p\in(1,\infty)$ are known. The unknown source belongs to
\[
 \mathcal F_\alpha
 :=\{f\in C^\alpha(\overline\Omega):f\text{ is real-valued}\}.
\]

For $e\in\mathbb S^{n-1}$, write $\ell_e(x)=e\cdot x$.
For sufficiently large $R$, let $u_{f,R,e}$ solve
\eqref{eq:problem} with boundary value $R\ell_e$, and define
\[
 \Lambda_f(R\ell_e)
 :=\left.\partial_\nu u_{f,R,e}\right|_{\partial\Omega},
\]
where $\nu$ is the outward unit normal. Our measurements determine
\begin{equation}\label{eq:limit-data}
 D_f(e)=\lim_{R\to\infty}
 \bigl(\Lambda_f(R\ell_e)-R(e\cdot\nu)\bigr).
\end{equation}
When counting directions, we regard $e$ and $-e$ as the same direction.

\vspace{3mm}

Our first result shows that, for $p\ne2$, the limiting data from any
infinite family of distinct unoriented directions determine the
source uniquely.

\vspace{2mm}

\begin{theorem}[{\bf Uniqueness of source recovery}]
\label{thm:recovery}
Assume $p\ne2$, and let $E\subset\mathbb S^{n-1}$ be
infinitely many distinct unoriented directions. If $f_1,f_2\in\mathcal F_\alpha$
satisfy
\[
 D_{f_1}(e)=D_{f_2}(e),\quad e\in E,
\]
then $f_1=f_2$ in $\overline\Omega$. The data $D_f(e)$, $e\in E$,
determine all polynomial moments of $f$ and give a reconstruction
converging uniformly on $\overline\Omega$.
\end{theorem}

We next give a stability estimate when all directions are measured.

\begin{theorem}[{\bf Logarithmic stability}]\label{thm:stability}
Assume $p\ne2$ and fix $M>0$. Let $f_1,f_2\in\mathcal F_\alpha$
satisfy
\[
 \|f_j\|_{C^\alpha(\overline\Omega)}\le M,    \quad j=1,2,
\]
and define
\[
 \delta:=\sup_{e\in\mathbb S^{n-1}}
 \|D_{f_1}(e)-D_{f_2}(e)\|_{C^0(\partial\Omega)}.
\]
Then there exist constants $C>0$ and $\delta_0\in(0,e^{-1})$,
depending only on $\Omega,n,p,\alpha,M$, such that
\begin{equation}\label{eq:stability-limit}
 \|f_1-f_2\|_{C^0(\overline\Omega)}
 \le C\left(\log\frac{1}{\delta}\right)^{-\alpha}
\end{equation}
whenever $0<\delta\le\delta_0$. If $\delta=0$, then
$f_1=f_2$ on $\overline\Omega$.
\end{theorem}

The following result shows that the logarithmic rate in
Theorem~\ref{thm:stability}, including the exponent $\alpha$, is optimal.
For $M>0$, set
\begin{equation}\label{eq:optimal-admissible-class}
 \mathcal A_M=
 \left\{f\in C^\alpha(\overline\Omega;\R):
                  \|f\|_{C^\alpha(\overline\Omega)}\le M\right\},
\end{equation}
and define the distance between the limiting data by
\begin{equation}\label{eq:optimal-data-distance}
 d(f_1,f_2):=\sup_{|e|=1}
       \|D_{f_1}(e)-D_{f_2}(e)\|_{C^0(\partial\Omega)}.
\end{equation}
The stability modulus on $\mathcal A_M $ is
\begin{equation}\label{eq:optimal-modulus-definition}
 \omega_M(t):=
 \sup\left\{\|f_1-f_2\|_{C^0(\overline\Omega)}:
       f_1,f_2\in\mathcal A_M,\ d(f_1,f_2)\le t\right\},
 \quad t>0.
\end{equation}

\vspace{2mm}

\begin{theorem}[{\bf Optimality of logarithmic stability}]\label{thm:optimal-stability}
Assume $p\ne2$ and fix $M>0$, then there are constants $c,C>0$
and $t_*>0$, depending only on $\Omega,n,p,\alpha,M$, such that
\begin{equation}\label{eq:optimal-two-sided-modulus}
 c\left(\log\frac{1}{t}\right)^{-\alpha}
 \le\omega_M(t)
 \le C\left(\log\frac{1}{t}\right)^{-\alpha},
 \qquad 0<t\le t_*<1.
\end{equation}
\end{theorem}

For boundary measurements at a large but finite amplitude, we obtain
the following consequence of Theorem~\ref{thm:stability}.

\vspace{2mm}

\begin{corollary}\label{cor:finite-amplitude}
Under the assumptions of Theorem~\ref{thm:stability}, define
\[
 \delta_R:=\sup_{e\in\mathbb S^{n-1}}
 \|\Lambda_{f_1}(R\ell_e)-\Lambda_{f_2}(R\ell_e)\|_{C^0(\partial\Omega)}.
\]
There exist constants $R_M\ge1$ and $C_*>0$, depending only on
$\Omega,n,p,\alpha,M$, such that
\begin{equation}\label{eq:stability-finite}
 \|f_1-f_2\|_{C^0(\overline\Omega)}
 \le C\left(\log\frac{1}{\delta_R+\frac{C_*}{R}}\right)^{-\alpha}
\end{equation}
for all $R\ge R_M$ satisfying
$\delta_R+\frac{C_*}{R}\le\delta_0$.
The constants $C$ and $\delta_0$ are those in
Theorem~\ref{thm:stability}.
\end{corollary}

\vspace{2mm}

Before proceeding further, we make the following important remarks.

\begin{remark}\label{rem:directions}
The set $E$ need not be dense in Theorem \ref{thm:recovery}. In fact, the limiting data from any
$N$ distinct unoriented directions determine all polynomial moments
of degree less than $2N$. They do not, in general, determine all moments of degree $2N$, so this threshold is optimal; see
Proposition~\ref{prop:finite-leading-directions} and
Remark~\ref{rem:finite-leading}. The uniqueness conclusion also holds if, for each $e\in E$,
\[
 \Lambda_{f_1}(R_j(e)\ell_e)
 =\Lambda_{f_2}(R_j(e)\ell_e)
\]
along a sequence $R_j(e)\to\infty$. The sequence may depend on $e$.
Indeed, subtracting the common affine term and passing to the limit
in \eqref{eq:limit-data} gives $D_{f_1}(e)=D_{f_2}(e)$.
\end{remark}

\begin{remark}
Theorem~\ref{thm:optimal-stability} rules out a uniform stability
estimate with modulus
$o\bigl((\log\frac{1}{\delta})^{-\alpha}\bigr)$.
The lower bound already holds for smooth sources supported in a
fixed interior ball. This optimality concerns the limiting data in
all directions; see Remark~\ref{rem:optimal-stability-scope}.
\end{remark}

\begin{remark}
Corollary~\ref{cor:finite-amplitude} does not require the sources
to vanish on $\partial\Omega$. For fixed $R$, the term
$\frac{C_*}{R}$ remains positive even when $\delta_R=0$,
so the estimate alone does not imply uniqueness at that amplitude.
The constants in the estimate may deteriorate as $p\to2$.
\end{remark}

\vspace{2mm}

\subsection{Related results and motivation}
For the linear Poisson equation, a general source cannot be recovered from boundary Dirichlet and Neumann data. Indeed, if $u$ solves $-\Delta u=f$, then $u+\psi$, with $\psi\in C_c^\infty(\Omega)$, has the same boundary traces but corresponds to the source $f-\Delta\psi$. Nonlinearities may remove this obstruction by providing additional information through boundary measurements. For semilinear elliptic equations, higher-order linearization has been used to recover nonlinear coefficients \cite{LLLS21a,LLLS21b,KU20}. Liimatainen and Lin \cite{LL24} studied the simultaneous recovery of a source and a nonlinear term, establishing uniqueness for certain polynomial and exponential nonlinearities and identifying a gauge obstruction in the general case. See also \cite{HL23} for related coefficient recovery results.

\vspace{1mm}

For quasilinear equations, C\^arstea et al. \cite{CFKKU21} proved a
global uniqueness result for isotropic conductivities depending
analytically on the solution and its gradient, using higher-order
linearization and complex geometrical optics solutions. More recently,
Liimatainen-Jaiswal \cite{LJ26} obtained simultaneous recovery of
an additive source and an unknown conductivity in a class of quasilinear
equations under additional structural assumptions. Kian~\cite{Kian24}
used affine boundary inputs and restricted boundary measurements to
study the determination of quasilinear terms. In the $p$-Laplace setting,
Salo and Zhong \cite{SZ12} obtained boundary determination of a
conductivity, while Guo, Kar and Salo \cite{GKS16} established uniqueness
results under monotonicity assumptions, using perturbations of affine
solutions in higher dimensions. Other coefficient recovery results
include \cite{BHKS18,LL26}. These problems concern conductivities or
multiplicative weights, rather than the additive source considered here.

\vspace{1mm}

Inverse source problems for fully nonlinear elliptic equations have
also been studied recently. Liimatainen and Lin \cite{LL25} considered
the planar Monge-Amp\`ere equation, and Lin-Lin-Wang \cite{LLW26}
used a second linearization to resolve a residual ambiguity for a class
of homogeneous Hessian equations. Another line of work exploits large
boundary data. C\^arstea and Ghosh \cite{CG26} reduced source recovery
for the Monge-Amp\`ere equation to the Euclidean X-ray transform;
Uhlmann and Zimmermann \cite{UZ26} extended related recovery results to
rough nonnegative sources using generalized boundary measurements.
For $k$-Hessian equations, Lin \cite{Lin26a} obtained affine-section
integral data from large boundary profiles. Large affine data were also
used in \cite{Lin26b} to recover a potential in an unnormalized
infinity-Laplacian equation. Although large boundary data have also been used in these works, the underlying integral transforms and recovery methods differ from those employed in the present paper.

\vspace{1mm}

The normalized $p$-Laplacian presents a different challenge: it is in
nondivergence form, and its principal matrix depends on the gradient
direction and is undefined when the gradient vanishes. In particular,
the linearization and integral-geometric methods discussed above do
not directly resolve the inverse source problem for this equation.
We use large affine boundary values to avoid critical points and
reduce the inverse problem to recovering polynomial moments from a
family of direction-dependent elliptic operators.

\vspace{2mm}

\subsection{Main contributions}

The main contributions of this paper are threefold.

\medskip
\noindent
(1). (\underline{Reduction to direction-dependent linear
inverse source problems}). We prescribe large affine boundary values
$u=R(e\cdot x)$ on $\partial\Omega$ and show that
\[
u_{f,R,e}
=R(e\cdot x)+w_{f,e}+O(R^{-1})
\quad\text{in }C^{2,\alpha}(\overline\Omega),
\]
where
\[
-L_e w_{f,e}=f\quad\text{in }\Omega,
\quad
w_{f,e}=0\quad\text{on }\partial\Omega,
\]
and $L_e=\bigl(\textbf{I}\mathrm{d_{n}}+(p-2)e\otimes e\bigr):D^2$. Thus the limiting normal derivative is
$D_f(e)=\partial_\nu w_{f,e}|_{\partial\Omega}$.
Unlike the higher-order or second linearization methods in
\cite{CFKKU21,LJ26,LLW26}, this reduction does not
differentiate the nonlinear boundary map.
Although affine boundary data also appear in \cite{Kian24},
that work recovers quasilinear terms, whereas our
direction-dependent limiting operators encode an additive
source; see Proposition~\ref{prop:forward} and
Section~\ref{subsec:boundary-limits} below.

\medskip
\noindent
(2). (\underline{Source recovery through polynomial
moments on complex quadrics}). For $m\geq0$, define
\[
 P_m(\zeta)=\int_\Omega f(x)(\zeta\cdot x)^m\,dx,
 \qquad
 Q_e(\zeta)=\zeta\cdot
 \bigl(\textbf{I}\mathrm{d_{n}}+(p-2)e\otimes e\bigr)\zeta.
\]
The data $D_f(e)$ determine $P_m$ on
$\{Q_e=0\}$. When $p\ne2$, the quadratics associated
with distinct unoriented directions are relatively prime.
Consequently, $N$ such directions recover every moment
of degree $m<2N$, and this threshold is sharp; any
infinite family of distinct directions therefore
determines $f$, without a density assumption.
In contrast to the X-ray or affine-section transforms
arising from large boundary data in \cite{CG26,Lin26a},
our recovery rests on algebraic relations among the
complex quadrics; see Lemma~\ref{lem:direction-quadrics} and
Propositions~\ref{prop:infinite-directions}--\ref{prop:finite-leading-directions} below.

\medskip
\noindent
(3). (\underline{Optimal logarithmic stability}). For measurements in all directions, angular Fourier
coefficients of the moment data give, with $\rho=f_1-f_2$,
\[
 |\widehat{\widetilde\rho}(\xi)|
 \leq C\delta e^{b|\xi|},
 \qquad
 \delta=\sup_{e\in\mathbb S^{n-1}}
 \|D_{f_1}(e)-D_{f_2}(e)\|_{C^0(\partial\Omega)}.
\]
Combining this bound with a boundary-normalized Fourier
cutoff yields, under an a priori $C^\alpha$ bound,
\[
 \|f_1-f_2\|_{C^0(\overline\Omega)}
 \leq C\left(\log\frac{1}{\delta}\right)^{-\alpha}
\]
for sufficiently small $\delta>0$, as well as a
finite-amplitude estimate with $\delta$ replaced by
$\delta_R+\frac{C_*}{R}$.
The optimality argument uses moment cancellation and smoothing,
following established instability mechanisms~\cite{RS18,KRS25}.
For our family of limiting source maps, we construct a single
sequence of smooth sources with bounded $C^\alpha$ norms and
$C^0$ norms at least $cm^{-\alpha}$, whose measurements are at
most $Ce^{-cm}$ uniformly over all directions. The resulting lower
bound matches the upper bound with the same exponent $\alpha$
and the same data norm; see Theorem~\ref{thm:optimal-stability}.
This determines the optimal stability rate for the limiting data.
The finite-amplitude estimate is an upper bound only.

\vspace{2mm}

\subsection{The strategy of the proof}

We first construct solutions with large affine boundary values
and identify the limiting boundary data. We next recover the
polynomial moments and reconstruct the source uniformly on
$\overline\Omega$. Measurements in all directions then yield logarithmic stability
and the corresponding estimate at finite amplitude. Finally, we
construct sources showing that the logarithmic rate for the limiting
data cannot be improved. The argument proceeds in five steps:

\medskip
\noindent
\emph{Step 1: construct the solutions and identify the limiting data.} We write $u_{f,R,e}=R\ell_e+W_{f,R,e}$ and solve for $W_{f,R,e}$
by a contraction argument. Uniform Schauder estimates give
\[
 W_{f,R,e}=w_{f,e}+O(R^{-1})
 \quad\text{in }C^{2,\alpha}(\overline\Omega),
\]
where $-L_ew_{f,e}=f$ and $w_{f,e}=0$ on $\partial\Omega$.
Quadratic barriers prove uniqueness among continuous viscosity
solutions. Taking normal derivatives then gives
$D_f(e)=\partial_\nu w_{f,e}|_{\partial\Omega}$.

\medskip
\noindent
\emph{Step 2: recover the polynomial moments.}
Set
\[
 P_m(\zeta)=\int_\Omega f(x)(\zeta\cdot x)^m\,dx,
 \quad Q_e(\zeta)=\zeta\cdot A_e\zeta.
\]
Green's identity determines $P_m$ on $\{Q_e=0\}$ from $D_f(e)$.
A polynomial that vanishes on this set is divisible by $Q_e$.
For $p\ne2$, the quadratics associated with distinct unoriented
directions are relatively prime. Thus the restrictions from
$N$ such directions determine $P_m$ whenever $m<2N$.
An infinite family of directions therefore determines every
$P_m$, and hence all polynomial moments of $f$.

\medskip
\noindent
\emph{Step 3: reconstruct the source up to the boundary.}
The recovered moments determine $\widehat{\widetilde f}$ through
the exponential power series. To recover $f$ uniformly on
$\overline\Omega$, we convolve $\widetilde f$ and $\mathbf1_\Omega$
with the same nonnegative kernel and take their ratio.
This normalization accounts for the possible jump of the zero
extension across $\partial\Omega$ and gives the reconstruction
in \eqref{eq:regularized-reconstruction}.

The proof of Theorem~\ref{thm:recovery} is summarized by
\[
\fbox{$\displaystyle
\{D_f(e)\}_{e\in E}
\xrightarrow{\eqref{eq:direction-moments}}
\{P_m|_{\{Q_e=0\}}\}_{m,e}
\xrightarrow{\mathrm{Prop.}\,\ref{prop:infinite-directions}}
\{P_m\}_{m\ge0}
\xrightarrow{\eqref{eq:moment-fourier-series}}
\widehat{\widetilde f}
\xrightarrow{\eqref{eq:regularized-reconstruction}}
f|_{\overline\Omega}
$}
\]
Here $ e\in E $ and $ m\ge0 $, and the reconstruction in the last
step converges uniformly on $ \overline\Omega $.

\medskip
\noindent
\emph{Step 4: prove logarithmic stability.}
For stability, we use measurements in all directions.
Rotating $e$ in a plane and taking angular Fourier coefficients
gives an explicit formula for the moments. Applied to
$\rho=f_1-f_2$, this formula yields
\[
 |\widehat{\widetilde\rho}(\xi)|
 \le C\delta e^{b|\xi|},
\]
where $\delta$ measures the difference between the limiting data.
With a kernel whose Fourier transform is supported in
$\{|\xi|\le T\}$, the normalized reconstruction gives
\[
 \|\rho\|_{C^0(\overline\Omega)}
 \le CMT^{-\alpha}+C\delta T^ne^{bT}.
\]
The first term is the approximation error, and the second comes
from the difference in the measurements. Choosing
$T=\frac{1}{2b}\log\frac{1}{\delta}$ proves
\eqref{eq:stability-limit}. Finally, the uniform $O(R^{-1})$
error from {\it Step 1} gives the estimate at finite amplitude.

\medskip
\noindent
\emph{Step 5: prove optimality of the logarithmic rate.}
Inside a fixed small ball, we combine disjoint smooth bumps so that
all moments of degree less than $2m$ vanish. Scaling the bumps
keeps their $C^\alpha$ norms bounded while their $C^0$ norms remain
at least $cm^{-\alpha}$. Away from the source ball, we expand the
fundamental solution of $-L_e$ in the source variable. Moment
cancellation removes the polynomial terms, and uniform ellipticity
controls the remainder and its derivatives by $Ce^{-cm}$ for every
direction $e$. A boundary correction, estimated by
Lemma~\ref{lem:uniform-linear}, transfers this bound to $D_f(e)$.
Choosing $m$ proportional to $\log\frac{1}{\delta}$ proves the
matching lower bound in Theorem~\ref{thm:optimal-stability}.

\vspace{2mm}

\noindent {\bf Organization of the paper.} In Section~\ref{sec:forward}, we construct solutions with large affine
boundary values and identify the limiting boundary data.
In Section~\ref{sec:direction-recovery}, we recover the source from its
polynomial moments and prove Theorem~\ref{thm:recovery}.
We also establish the sharp degree bound for moment recovery
from finitely many directions. In Section~\ref{sec:stability}, we derive
the angular inversion formula and prove
Theorems~\ref{thm:stability} and~\ref{thm:optimal-stability},
together with Corollary~\ref{cor:finite-amplitude}.

\vspace{2mm}

\noindent {\bf Notation.} We summarize below the basic notation used throughout the paper.

\begin{itemize}
\item For matrices, we denote $A:B=\operatorname{tr}(A^TB)$.

\item For $ \zeta \in \mathbb{C}^{n}$, we write $|\zeta|^2=\sum_{j=1}^{n}|\zeta_j|^2$.

\item For a multi-index $\beta\in\mathbb N_0^n$, we write
\[
 |\beta|=\sum_{j=1}^n\beta_j,\quad
 \beta!=\prod_{j=1}^n\beta_j!,\quad
 x^\beta=\prod_{j=1}^n x_j^{\beta_j}.
\]

\item We denote the zero extension of $f$ by $\widetilde f$ and use
the Fourier transform convention
\[
 \widehat h(\xi)=\int_{\R^n}e^{-ix\cdot\xi}h(x)\,dx.
\]

\item $ \textbf{I}\mathrm{d_{n}} $ denotes the $ n \times n $ identity matrix.

\item
$C$ shall denote a generic positive constant which may vary in different inequalities.
\end{itemize}

\vspace{4mm}

\section{Preliminaries}\label{sec:forward}

In this section, we justify the boundary measurements used in the
inverse problem. We first establish uniform estimates for the linear
Dirichlet problems. These estimates allow us to construct solutions
with large affine boundary values and nonvanishing gradients.
We also prove uniqueness among continuous viscosity solutions.
Finally, we identify the limiting boundary data and establish their Lipschitz dependence on the direction.

\vspace{1mm}

For $\xi\ne0$, set
\[
 A(\xi)=\textbf{I}\mathrm{d_{n}}+(p-2)\frac{\xi\otimes\xi}{|\xi|^2}.
\]
Then
\[
 -\Delta_p^{\mathrm{N}} u=-A(Du):D^2u,
 \quad\text{where }Du\ne0.
\]
The eigenvalues of $A(\xi)$ are $1$ on $\xi^\perp$ and $p-1$
in the direction $\xi$. Thus, with
\[
 \lambda_*=\min\{1,p-1\},
 \qquad
 \Lambda_*=\max\{1,p-1\},
\]
we have
\[
 \lambda_*\textbf{I}\mathrm{d_{n}}\le A(\xi)\le\Lambda_*\textbf{I}\mathrm{d_{n}},
 \qquad
 \operatorname{tr}A(\xi)=n+p-2,
 \qquad
 A(t\xi)=A(\xi)\quad(t\ne0).
\]
For a unit vector $e$, write
\[
 A_e=A(e),\qquad
 L_e=A_e:D^2,\qquad
 \ell_e(x)=e\cdot x.
\]

\subsection{Definition of a viscosity solution}
We use the notion of viscosity solution in~\cite[Definition~2.1]{APR17}.

\begin{definition}\label{Sec2:def1}
We call an upper semicontinuous function $u:\Omega\to\R$ a viscosity
subsolution of $-\Delta_p^{\mathrm{N}} u=f$ if every
$\phi\in C^2(\Omega)$ for which $u-\phi$ has a local maximum at $x_0\in\Omega$ satisfies
\[
 \begin{cases}
 -A(D\phi(x_0)):D^2\phi(x_0)\le f(x_0),
 & D\phi(x_0)\ne0,\\[1mm]
 -\Delta\phi(x_0)
 -(p-2)\lambda_{\max}(D^2\phi(x_0))\le f(x_0),
 & D\phi(x_0)=0,\quad p\ge2,\\[1mm]
 -\Delta\phi(x_0)
 -(p-2)\lambda_{\min}(D^2\phi(x_0))\le f(x_0),
 & D\phi(x_0)=0,\quad 1<p<2.
 \end{cases}
\]

\medskip
\noindent
Similarly, we call a lower semicontinuous function $u:\Omega\to\R$ a viscosity supersolution of $-\Delta_p^{\mathrm{N}} u=f$ if every
$\phi\in C^2(\Omega)$ for which $u-\phi$ has a local minimum at $x_0\in\Omega$ satisfies
\[
 \begin{cases}
 -A(D\phi(x_0)):D^2\phi(x_0)\ge f(x_0),
 & D\phi(x_0)\ne0,\\[1mm]
 -\Delta\phi(x_0)
 -(p-2)\lambda_{\min}(D^2\phi(x_0))\ge f(x_0),
 & D\phi(x_0)=0,\quad p\ge2,\\[1mm]
 -\Delta\phi(x_0)
 -(p-2)\lambda_{\max}(D^2\phi(x_0))\ge f(x_0),
 & D\phi(x_0)=0,\quad 1<p<2.
 \end{cases}
\]

\medskip
\noindent
We say that a function $u\in C(\Omega)$ is a viscosity solution of $ -\Delta_p^{\mathrm{N}} u=f $ if it is both a viscosity subsolution and a viscosity supersolution.
\end{definition}

\subsection{Uniform estimates}

Set
\[
 Y=C^\alpha(\overline\Omega),
 \qquad
 X=\{v\in C^{2,\alpha}(\overline\Omega):
                   v|_{\partial\Omega}=0\}.
\]
We use the usual H\"older norms and write
$\|g\|_\alpha=\|g\|_{C^\alpha(\overline\Omega)}$ and
$\|v\|_X=\|v\|_{C^{2,\alpha}(\overline\Omega)}$ for $v\in X$.
The continuity of the boundary trace makes $X$ a closed subspace
of $C^{2,\alpha}(\overline\Omega)$, so $X$ is a Banach space.

The next lemma provides the linear inverse used to construct the
nonlinear correction. Its normal trace estimate will then convert
convergence of the solutions into convergence of the boundary data.

\begin{lemma}\label{lem:uniform-linear}
For every unit vector $e$, the zero Dirichlet inverse
$P_e=(-L_e)^{-1}:Y\to X$ exists. There are constants $C_0\ge1$
and $C_N>0$, depending only on $\Omega,n,p,\alpha$, such that
\begin{equation}\label{Sec2:lemma1:bound}
   \|P_eg\|_X\le C_0\|g\|_\alpha,
 \qquad g\in Y,
\end{equation}
and
\begin{equation}\label{eq:normal-trace-bound}
 \|\partial_\nu v\|_{C^{1,\alpha}(\partial\Omega)}
 \le C_N\|v\|_{C^{2,\alpha}(\overline\Omega)},
 \quad v\in C^{2,\alpha}(\overline\Omega).
\end{equation}
\end{lemma}

\begin{proof}
The operator $L_e$ has constant coefficients, ellipticity constants
$\lambda_*,\Lambda_*$, and no zeroth-order term. Since
$\partial\Omega$ is of class $C^{2,\alpha}$, the Dirichlet solvability
theorem \cite[Theorem~6.14]{GT01}, applied to $L_ev=-g$, gives
a unique $v\in X$ satisfying
\[
 -L_ev=g\quad\text{in }\Omega,
 \qquad
 v=0\quad\text{on }\partial\Omega.
\]
The global Schauder estimate \cite[Theorem~6.6]{GT01} yields
\begin{equation}\label{Sec2:lemma2:eq1}
   \|v\|_X
 \le C_S\bigl(\|g\|_\alpha+\|v\|_\infty\bigr),
\end{equation}
where $C_S$ is a positive constant independent of $ e $.

To estimate $\|v\|_\infty$, define
\[
 \Phi(x)=1+\sup_{y\in\overline\Omega}|y|^2-|x|^2,
 \quad
 c_g=\frac{\|g\|_\infty}{2(n+p-2)},
\]
so that $\Phi\ge1$ on $\overline\Omega$ and
\[
 -L_e\Phi=2(n+p-2).
\]
Since $v=0$ on $\partial\Omega$, we have
\[
 v-c_g\Phi=-v-c_g\Phi=-c_g\Phi\le0
 \quad\text{on }\partial\Omega.
\]
Moreover,
\[
 L_e(v-c_g\Phi)=-g+\|g\|_\infty\ge0,
 \quad   \text{and}  \quad
 L_e(-v-c_g\Phi)=g+\|g\|_\infty\ge0.
\]
The weak maximum principle \cite[Theorem~3.1]{GT01} gives
\[
 |v|\le c_g\Phi
 \quad\text{on }\overline\Omega.
\]
Substituting this bound into \eqref{Sec2:lemma2:eq1} gives
\[
 \|v\|_X
 \le C_S\left(
       1+\frac{\|\Phi\|_\infty}{2(n+p-2)}
       \right)\|g\|_\alpha.
\]
This proves \eqref{Sec2:lemma1:bound} after choosing $C_0\ge1$.

Finally, $\nu\in C^{1,\alpha}(\partial\Omega)$, and the boundary
trace of $Dv$ belongs to $C^{1,\alpha}(\partial\Omega)$.
Applying the product estimate to
\[
 \partial_\nu v=\sum_{j=1}^n\nu_j\partial_jv
\]
in a finite boundary atlas gives \eqref{eq:normal-trace-bound}.
\end{proof}

For a fixed source $f\in Y$, define
\[
 w_e=w_{f,e}:=P_ef.
\]
Thus
\[
 -L_ew_e=f\quad\text{in }\Omega,
 \qquad
 w_e=0\quad\text{on }\partial\Omega,
 \qquad
 \|w_e\|_X\le C_0\|f\|_\alpha.
\]
We next show that $w_e$ approximates the correction to the affine
function $R\ell_e$ as $R\to\infty$.

\subsection{Existence and uniqueness}
The inverse $ P_e $ from Lemma~\ref{lem:uniform-linear} allows us to
solve for the zero-boundary correction by a contraction argument. The following result also establishes uniqueness in the viscosity class, ensuring that the corresponding boundary measurement is well defined.

\begin{proposition}\label{prop:forward}
Fix $M>0$. There are $R_M\ge1$ and $C>0$, depending only on
$\Omega,n,p,\alpha,M$, such that, whenever
$\|f\|_\alpha\le M$, $|e|=1$, and $R\ge R_M$, the problem
\[
 \begin{cases}
  -\Delta_p^{\mathrm{N}} u=f&\text{in }\Omega,   \\
  u=R\ell_e&\text{on }\partial\Omega
 \end{cases}
\]
has a unique viscosity solution attaining the boundary
values pointwise. Moreover, $ u_{f,R,e}  \in C^{2,\alpha}(\overline\Omega)$, and the solution has the form
$u_{f,R,e}=R\ell_e+W_{f,R,e}$, where $W_{f,R,e}\in X$ and
\begin{equation}\label{forward:bounds}
 \begin{aligned}
 \|W_{f,R,e}\|_X
 &\le C\|f\|_\alpha,\\
 \|W_{f,R,e}-w_e\|_X
 &\le\frac{C\|f\|_\alpha^2}{R},
 \qquad
 |Du_{f,R,e}|\ge\frac{R}{2}
 \quad\text{on }\overline\Omega.
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
We divide the proof into the following four steps.

\smallskip
\noindent
\emph{Step 1: derive the equation for the correction.}
Put $\mu=\frac{1}{R}$ and write
\[
 u=R\ell_e+W,\qquad W\in X.
\]
Then
\[
 Du=R(e+\mu DW),\qquad D^2u=D^2W.
\]
By the homogeneity of $A$, the equation becomes
\[
 -A(e+\mu DW):D^2W=f,
\]
provided $e+\mu DW\ne0$. Separating the constant coefficient
part gives
\[
 -L_eW=f+\mathcal N_{e,\mu}(W),
 \qquad
 \mathcal N_{e,\mu}(W)
 =\bigl(A(e+\mu DW)-A_e\bigr):D^2W.
\]
Therefore Lemma~\ref{lem:uniform-linear} reduces the problem to
the fixed point equation
\begin{equation}\label{forward:fixedpoint}
 W=\mathcal T(W):=P_e\bigl(f+\mathcal N_{e,\mu}(W)\bigr).
\end{equation}

Set
\[
 K=2C_0(M+1),
 \qquad
 \mathcal B_K=\{W\in X:\|W\|_X\le K\}.
\]
Assume
\[
 \mu K\le\frac{1}{4}.
\]
Then $e+\mu DW$ lies in
$\overline{B_{\frac{1}{4}}(e)}$ for every $W\in\mathcal B_K$.
In particular, these gradients stay away from zero.

\smallskip
\noindent
\emph{Step 2: estimate the nonlinear term.}
We recall the H\"older product inequalities
\begin{equation}\label{Prop23-Step2:eq1}
   [ab]_\alpha
 \le\|a\|_\infty[b]_\alpha+\|b\|_\infty[a]_\alpha,
 \qquad
 \|ab\|_\alpha\le\|a\|_\alpha\|b\|_\alpha.
\end{equation}
We also use
\begin{equation}\label{Prop23-Step2:eq2}
  \|Dv\|_\alpha+\|D^2v\|_\alpha
 \le C\|v\|_X,\qquad v\in X.
\end{equation}

To estimate the coefficient difference, we take
$W_0,W_1\in\mathcal B_K$ and set
\[
 g_j=e+\mu DW_j,\qquad
 g_t=(1-t)g_0+tg_1,\qquad 0\le t\le1.
\]
Since $\mu K\le\frac{1}{4}$, all values of $g_t$ lie in
$\overline{B_{\frac{1}{4}}(e)}$. Moreover,
\[
 [g_t]_\alpha
 \le\mu\bigl((1-t)[DW_0]_\alpha+t[DW_1]_\alpha\bigr)
 \le C\mu K.
\]
The balls $\overline{B_{\frac{1}{4}}(e)}$ lie in the fixed annulus
\[
 \left\{\xi\in\R^n:
       \frac{1}{2}\le|\xi|\le\frac{3}{2}\right\},
\]
where the first two derivatives of $A$ are bounded uniformly.
Since each ball is convex, the mean value formula gives
\[
 |DA(g_t(x))-DA(g_t(y))|
 \le C|g_t(x)-g_t(y)|.
\]
Consequently,
\[
 \|DA(g_t)\|_\infty\le C,\qquad
 [DA(g_t)]_\alpha\le C[g_t]_\alpha\le C\mu K,
\]
and hence $\|DA(g_t)\|_\alpha\le C$.

Applying the mean value formula again gives
\[
 A(g_1)-A(g_0)
 =\int_0^1 DA(g_t)[g_1-g_0]\,dt.
\]
For each $t$, applying the product estimate \eqref{Prop23-Step2:eq1} to the contraction $ DA(g_t)[g_1-g_0] $ gives
\[
 \begin{aligned}
 \|DA(g_t)[g_1-g_0]\|_\alpha
 &\le C\|DA(g_t)\|_\alpha\|g_1-g_0\|_\alpha\\
 &\le C\|g_1-g_0\|_\alpha.
 \end{aligned}
\]
Integrating in $t$ and using
$g_1-g_0=\mu D(W_1-W_0)$, we obtain
\begin{equation}\label{eq:holder-composition}
 \begin{aligned}
 \|A(g_1)-A(g_0)\|_\alpha
 &\le\int_0^1
       \|DA(g_t)[g_1-g_0]\|_\alpha\,dt\\
 &\le C\|g_1-g_0\|_\alpha\\
 &=C\mu\|D(W_1-W_0)\|_\alpha\\
 &\le C\mu\|W_1-W_0\|_X,
 \end{aligned}
\end{equation}
where $ C > 0 $ is a constant independent of $e$ and $\mu$ under the condition $\mu K\le\frac{1}{4}$.

We now apply this estimate to $\mathcal N_{e,\mu}(W)$.
Taking $W_0=0$ and $W_1=W$ in
\eqref{eq:holder-composition} gives
\[
 \|A(e+\mu DW)-A_e\|_\alpha
 \le C\mu\|W\|_X.
\]
Write $B=A(e+\mu DW)-A_e$. Since
\[
 \mathcal N_{e,\mu}(W)
 =B:D^2W
 =\sum_{i,j=1}^n B_{ij}\partial_{ij}W,
\]
applying the product estimate again gives
\begin{equation}\label{eq:nonlinear-size}
 \begin{aligned}
 \|\mathcal N_{e,\mu}(W)\|_\alpha
 &\le\sum_{i,j=1}^n
       \|B_{ij}\partial_{ij}W\|_\alpha\\
 &\le\sum_{i,j=1}^n
       \|B_{ij}\|_\alpha\|\partial_{ij}W\|_\alpha\\
 &\le C\|B\|_\alpha\|D^2W\|_\alpha\\
 &\le C_1\mu\|W\|_X^2.
 \end{aligned}
\end{equation}

Finally, take $W_1,W_2\in\mathcal B_K$ and write
$g_j=e+\mu DW_j$. Adding and subtracting
$(A(g_1)-A_e):D^2W_2$, we find
\[
 \begin{aligned}
 \mathcal N_{e,\mu}(W_1)-\mathcal N_{e,\mu}(W_2)
 &=(A(g_1)-A_e):D^2(W_1-W_2)\\
 &\quad+(A(g_1)-A(g_2)):D^2W_2.
 \end{aligned}
\]
Applying \eqref{eq:holder-composition} to the pairs $(W_1,0)$
and $(W_1,W_2)$, respectively, gives
\[
 \|A(g_1)-A_e\|_\alpha
 \le C\mu\|W_1\|_X,
 \qquad
 \|A(g_1)-A(g_2)\|_\alpha
 \le C\mu\|W_1-W_2\|_X.
\]
By \eqref{Prop23-Step2:eq1}--\eqref{eq:holder-composition}, we obtain
\begin{equation}\label{eq:nonlinear-difference}
 \begin{aligned}
 &\|\mathcal N_{e,\mu}(W_1)
          -\mathcal N_{e,\mu}(W_2)\|_\alpha\\
 &\quad\le
 C\|A(g_1)-A_e\|_\alpha
       \|D^2(W_1-W_2)\|_\alpha\\
 &\qquad\quad+
 C\|A(g_1)-A(g_2)\|_\alpha
       \|D^2W_2\|_\alpha\\
 &\quad\le
 C\mu\bigl(\|W_1\|_X+\|W_2\|_X\bigr)
       \|W_1-W_2\|_X\\
 &\quad\le C_1\mu K\|W_1-W_2\|_X,
 \end{aligned}
\end{equation}
where we have used $\|W_j\|_X\le K$ in the last inequality.

\smallskip
\noindent
\emph{Step 3: establish existence and estimate the correction.}
Choose $R_M$ sufficiently large that, for $ R\ge R_M $,
\[
 \mu K\le\frac{1}{4},
 \qquad
 C_0C_1\mu K\le\frac{1}{2}.
\]
Lemma~\ref{lem:uniform-linear} and
\eqref{eq:nonlinear-size} imply
\[
 \|\mathcal T(W)\|_X
 \le C_0M+C_0C_1\mu K^2
 \le C_0M+\frac{K}{2}<K.
\]
Similarly, \eqref{eq:nonlinear-difference} gives
\[
 \|\mathcal T(W_1)-\mathcal T(W_2)\|_X
 \le C_0C_1\mu K\|W_1-W_2\|_X
 \le\frac{1}{2}\|W_1-W_2\|_X.
\]
Thus $\mathcal T$ is a contraction of the complete set
$\mathcal B_K$ into itself. By the contraction mapping theorem \cite[Theorem~5.1]{GT01}, $\mathcal T$ has a unique fixed point $W\in\mathcal B_K$.

Since $\mathcal T(0)=P_ef$, the contraction estimate also gives
\[
 \|W\|_X
 \le\|\mathcal T(W)-\mathcal T(0)\|_X+\|P_ef\|_X
 \le\frac{1}{2}\|W\|_X+C_0\|f\|_\alpha.
\]
Therefore,
\[
 \|W\|_X\le2C_0\|f\|_\alpha.
\]
Subtracting $w_e=P_ef$ from \eqref{forward:fixedpoint}, we find
\[
 W-w_e=P_e\mathcal N_{e,\mu}(W).
\]
Consequently,
\[
 \|W-w_e\|_X
 \le C_0C_1\mu\|W\|_X^2
 \le\frac{C\|f\|_\alpha^2}{R}.
\]
Also,
\[
 |Du|
 =R|e+\mu DW|
 \ge R(1-\mu K)
 \ge\frac{R}{2}.
\]
Thus $u=R\ell_e+W$ solves the original equation classically.

It is also a viscosity solution. Indeed, if a $C^2$ function
$\phi$ touches $u$ from above at $x_0$, then
\[
 D\phi(x_0)=Du(x_0)\ne0,
 \qquad
 D^2\phi(x_0)\ge D^2u(x_0).
\]
The positivity of $A(Du(x_0))$ gives
\[
 -A(D\phi(x_0)):D^2\phi(x_0)
 \le -A(Du(x_0)):D^2u(x_0)=f(x_0).
\]
Similarly, we obtain the reverse inequality.

\smallskip
\noindent
\emph{Step 4: conclusion.}
The contraction argument gives uniqueness only within
$\mathcal B_K$. To compare the constructed solution with an
arbitrary continuous viscosity solution, we use strict quadratic
perturbations.

Write $U=R\ell_e+W$ and let $\Phi$ be the function defined in the
proof of Lemma~\ref{lem:uniform-linear}. Recall that
\[
 \Phi\ge1,\qquad D^2\Phi=-2\textbf{I}\mathrm{d_{n}}.
\]
For $0<\varepsilon\le1$, set
\[
 U_\varepsilon^\pm=U\pm\varepsilon\Phi.
\]
Choose $R_M$ sufficiently large so that
\[
 \mu\bigl(K+\|D\Phi\|_\infty\bigr)\le\frac{1}{2}.
\]
Then
\[
 g=e+\mu DW,
 \qquad
 g_\varepsilon^\pm
 =g\pm\mu\varepsilon D\Phi
\]
lie in $\overline{B_{\frac{1}{2}}(e)}$. In particular,
\[
 |DU_\varepsilon^\pm|\ge\frac{R}{2}.
\]

Using the equation for $U$, $D^2\Phi=-2\textbf{I}\mathrm{d_{n}}$, and
$\operatorname{tr}A=n+p-2$, we obtain
\[
 -\Delta_p^N U_\varepsilon^\pm-f
 =-\bigl(A(g_\varepsilon^\pm)-A(g)\bigr):D^2W
       \pm2\varepsilon(n+p-2).
\]
The segment joining $g$ to $g_\varepsilon^\pm$ lies in
$\overline{B_{\frac{1}{2}}(e)}$, hence in the fixed annulus
used in {\it Step~2}. The bound for $DA$ and the estimate for $W$ give
\[
 \begin{aligned}
 \left|
 \bigl(A(g_\varepsilon^\pm)-A(g)\bigr):D^2W
 \right|
 &\le C\mu\varepsilon
       \|D\Phi\|_\infty\|D^2W\|_\infty\\
 &\le C_M\mu\varepsilon,
 \end{aligned}
\]
where $C_M > 0 $ is independent of $R,e,\varepsilon$.
Increasing $R_M$ once more, we may assume
$C_M\mu\le n+p-2$. Therefore
\[
 -\Delta_p^N U_\varepsilon^+
 \ge f+\varepsilon(n+p-2),
 \qquad
 -\Delta_p^N U_\varepsilon^-
 \le f-\varepsilon(n+p-2).
\]

Let $v\in C(\overline\Omega)$ be a viscosity solution with
$v=R\ell_e$ on $\partial\Omega$. Then
\[
 v-U_\varepsilon^+=-\varepsilon\Phi\le-\varepsilon \quad \text{ on} \ \partial\Omega.
\]
If $v-U_\varepsilon^+$ had a positive maximum $m$, it would be
attained at an interior point $x_0$. The function
$U_\varepsilon^++m$ would then touch $v$ from above at $x_0$,
with nonzero gradient. The subsolution inequality would give
\[
 -\Delta_p^N U_\varepsilon^+(x_0)\le f(x_0),
\]
contradicting the strict inequality above. Thus
$v\le U_\varepsilon^+$ on $\overline\Omega$.

Similarly,
\[
 v-U_\varepsilon^-=\varepsilon\Phi\ge\varepsilon
 \quad\text{on }\partial\Omega.
\]
A negative minimum $m$ of $v-U_\varepsilon^-$ would be attained
at an interior point $x_1$. There, $U_\varepsilon^-+m$ would
touch $v$ from below with nonzero gradient, so
\[
 -\Delta_p^N U_\varepsilon^-(x_1)\ge f(x_1),
\]
again a contradiction. Hence
\[
 U-\varepsilon\Phi\le v\le U+\varepsilon\Phi
 \quad\text{on }\overline\Omega.
\]
Letting $\varepsilon \to 0$ gives $v=U$.
\end{proof}

\subsection{Boundary limits and dependence on the direction}
\label{subsec:boundary-limits}

For $\|f\|_\alpha\le M$ and $R\ge R_M$,
Proposition~\ref{prop:forward} ensures that the measurement
\[
 \Lambda_f(R\ell_e)
 =\left.\partial_\nu u_{f,R,e}\right|_{\partial\Omega}
\]
is well defined. We first identify its limit after subtracting
the normal derivative of the affine function $R\ell_e$.

Since $u_{f,R,e}=R\ell_e+W_{f,R,e}$,
\[
 \Lambda_f(R\ell_e)-R(e\cdot\nu)
 =\left.\partial_\nu W_{f,R,e}\right|_{\partial\Omega}.
\]
By \eqref{eq:normal-trace-bound} and \eqref{forward:bounds},
\[
 \begin{aligned}
 \|\partial_\nu W_{f,R,e}
       -\partial_\nu w_e\|_{C^{1,\alpha}(\partial\Omega)}
 &\le C_N\|W_{f,R,e}-w_e\|_X  \le\frac{C\|f\|_\alpha^2}{R}.
 \end{aligned}
\]
Therefore,
\[
 D_f(e)
 =\lim_{R\to\infty}
       \bigl(\Lambda_f(R\ell_e)-R(e\cdot\nu)\bigr)
 =\left.\partial_\nu w_e\right|_{\partial\Omega},
\]
with convergence in $C^{1,\alpha}(\partial\Omega)$.
The estimate is uniform in $e$ and in sources satisfying
$\|f\|_\alpha\le M$:
\begin{equation}\label{eq:boundary-error}
 \sup_{|e|=1}
 \|\Lambda_f(R\ell_e)-R(e\cdot\nu)-D_f(e)\|_
       {C^{1,\alpha}(\partial\Omega)}
 \le\frac{C_M}{R},
 \qquad R\ge R_M.
\end{equation}

We next estimate the dependence of $D_f(e)$ on $e$.
For $e,e'\in\mathbb S^{n-1}$, subtracting the linear equations
for $w_e$ and $w_{e'}$ gives
\[
 \begin{cases}
 -L_e(w_e-w_{e'})
   =(A_e-A_{e'}):D^2w_{e'}&\text{in }\Omega,\\
 w_e-w_{e'}=0&\text{on }\partial\Omega.
 \end{cases}
\]
Since
\[
 A_e-A_{e'}
 =(p-2)\bigl((e-e')\otimes e
                 +e'\otimes(e-e')\bigr),
\]
we have
\[
 \|A_e-A_{e'}\|\le2|p-2|\,|e-e'|.
\]
Applying \eqref{Sec2:lemma1:bound} and using
$\|w_{e'}\|_X\le C_0\|f\|_\alpha$, we obtain
\[
 \begin{aligned}
 \|w_e-w_{e'}\|_X
 &\le C_0\|(A_e-A_{e'}):D^2w_{e'}\|_\alpha\\
 &\le C\|A_e-A_{e'}\|\|w_{e'}\|_X\\
 &\le C\|f\|_\alpha|e-e'|.
 \end{aligned}
\]
By \eqref{eq:normal-trace-bound}, it follows that
\[
 \begin{aligned}
 \|D_f(e)-D_f(e')\|_{C^{1,\alpha}(\partial\Omega)}
 &\le C_N\|w_e-w_{e'}\|_X\\
 &\le C\|f\|_\alpha|e-e'|.
 \end{aligned}
\]
Thus $e\mapsto D_f(e)$ is Lipschitz continuous with values in
$C^{1,\alpha}(\partial\Omega)$. In particular, the angular
integrals used below are well defined.

Finally, $A_{-e}=A_e$, so $w_{-e}$ and $w_e$ solve the same
linear Dirichlet problem. Uniqueness gives
\[
 w_{-e}=w_e,\qquad D_f(-e)=D_f(e).
\]
Hence $D_f(e)$ depends only on the line $\R e$.

\vspace{4mm}

\section{Recovery of the source: Proof of Theorem~\ref{thm:recovery}}
\label{sec:direction-recovery}

We first show that the limiting data from $N$ distinct
unoriented directions determine all moments of degree less than
$2N$. Thus an infinite family of such directions determines
every moment. We then construct distinct sources with the same
limiting data in finitely many directions and prove that the
degree bound is sharp. Finally, we recover the Fourier transform
from the moments and use normalized convolutions to reconstruct
$f$ uniformly on $\overline\Omega$.

\vspace{1mm}

Throughout this section, we assume $p\ne2$. For $\zeta\in\C^n$ and
$m\in\mathbb N_0$, define
\begin{equation}\label{eq:moment-definitions}
 Q_e(\zeta)=\zeta\cdot A_e\zeta,\qquad
 P_m(\zeta)=\int_\Omega f(x)(\zeta\cdot x)^m\,dx.
\end{equation}
The multinomial formula gives
\begin{equation}\label{eq:moment-coefficients}
 P_m(\zeta)=\sum_{|\beta|=m}\frac{m!}{\beta!}\mu_\beta\zeta^\beta,
 \qquad
 \mu_\beta=\int_\Omega f(x)x^\beta\,dx.
\end{equation}
Thus \eqref{eq:moment-coefficients} identifies the coefficients
of $P_m$ with all moments of degree $m$.

\subsection{Moment identities and polynomial interpolation}

We first express the restrictions of $P_m$ in terms of the data.
Let $w_e=w_{f,e}$ be the linear correction identified in
Section~\ref{sec:forward}:
\begin{equation}\label{eq:moment-linear-problem}
 \begin{cases}
  -L_ew_e=f&\text{in }\Omega,\\
  w_e=0&\text{on }\partial\Omega,
 \end{cases}
 \qquad D_f(e)=\partial_\nu w_e|_{\partial\Omega}.
\end{equation}
For $m\ge2$, differentiating twice gives
\begin{equation}\label{eq:moment-hessian}
 D^2(\zeta\cdot x)^m
 =m(m-1)(\zeta\cdot x)^{m-2}\zeta\otimes\zeta.
\end{equation}
Taking the matrix inner product of \eqref{eq:moment-hessian}
with $A_e$ and using \eqref{eq:moment-definitions}, we obtain
\begin{equation}\label{eq:moment-polynomial-action}
 L_e(\zeta\cdot x)^m
 =m(m-1)Q_e(\zeta)(\zeta\cdot x)^{m-2}.
\end{equation}
For $m=0,1$, the Hessian vanishes. Consequently,
\eqref{eq:moment-polynomial-action} implies that
$v(x)=(\zeta\cdot x)^m$ is $L_e$-harmonic whenever $Q_e(\zeta)=0$.

Since $A_e$ is constant and symmetric, the product rule yields
\begin{equation}\label{eq:moment-divergence}
 \begin{aligned}
 \operatorname{div}(vA_eDw_e-w_eA_eDv)
 &=Dv\cdot A_eDw_e+vL_ew_e
       -Dw_e\cdot A_eDv-w_eL_ev\\
 &=vL_ew_e-w_eL_ev.
 \end{aligned}
\end{equation}
The two gradient terms cancel by symmetry of $A_e$.
Integrating \eqref{eq:moment-divergence} gives
\begin{equation}\label{eq:moment-green-identity}
 \int_\Omega(vL_ew_e-w_eL_ev)\,dx
 =\int_{\partial\Omega}
       (v\,\nu\cdot A_eDw_e-w_e\,\nu\cdot A_eDv)\,dS.
\end{equation}
The zero trace in \eqref{eq:moment-linear-problem} makes all
tangential derivatives of $w_e$ vanish. Thus
\begin{equation}\label{eq:moment-boundary-gradient}
 Dw_e=(\partial_\nu w_e)\nu=D_f(e)\nu,
 \qquad \nu\cdot A_eDw_e=(\nu\cdot A_e\nu)D_f(e)
 \quad\text{on }\partial\Omega.
\end{equation}
Since $w_e\in C^{2,\alpha}(\overline\Omega)$ and $v$ is a
polynomial, Green's identity \eqref{eq:moment-green-identity}
applies. For complex $v$, we apply it to the real and imaginary
parts separately.

By \eqref{eq:moment-linear-problem} and $L_ev=0$, the volume
integral equals $-P_m(\zeta)$. The boundary condition $w_e=0$
eliminates the second boundary term. Substituting
\eqref{eq:moment-boundary-gradient} into the remaining term gives
\begin{equation}\label{eq:direction-moments}
 P_m(\zeta)
 =-\int_{\partial\Omega}
    (\nu\cdot A_e\nu)D_f(e)(x)(\zeta\cdot x)^m\,dS(x),
 \qquad Q_e(\zeta)=0.
\end{equation}
Thus, for each measured direction $e$, the data $D_f(e)$
determine $P_m(\zeta)$ at every point satisfying $Q_e(\zeta)=0$.

The next lemma shows how restrictions from different
directions combine.

\begin{lemma}\label{lem:direction-quadrics}
A polynomial in $\C[\zeta_1,\ldots,\zeta_n]$ vanishing on
$\{Q_e=0\}$ is divisible by $Q_e$.
If $e'\ne\pm e$, then $Q_e$ and $Q_{e'}$ are relatively prime.
\end{lemma}

\begin{proof}
The proof proceeds in two steps.

\smallskip
\noindent
\emph{Step 1: prove divisibility.}
Since $A_e$ is real, symmetric and positive definite, an
orthogonal change of coordinates gives
\begin{equation}\label{eq:quadric-diagonal}
 Q_e(\zeta)=\lambda_n\zeta_n^2+s(\zeta'),
 \qquad
 s(\zeta')=\sum_{j=1}^{n-1}\lambda_j\zeta_j^2,
 \qquad \lambda_j>0,
\end{equation}
where $\zeta'=(\zeta_1,\ldots,\zeta_{n-1})$.
Because $\lambda_n\ne0$, division by $Q_e$ as a polynomial
in $\zeta_n$ leaves a remainder of degree at most one:
\begin{equation}\label{eq:quadric-division}
 H=Q_eS+U(\zeta')\zeta_n+V(\zeta'),
\end{equation}
where $S,U,V$ are polynomials.

Suppose that $H$ vanishes on $\{Q_e=0\}$.
For each $\zeta'$ with $s(\zeta')\ne0$,
\eqref{eq:quadric-diagonal} has two distinct nonzero roots
$r$ and $-r$ in $\zeta_n$. Since $H$ vanishes at both points,
\eqref{eq:quadric-division} yields
\begin{equation}\label{eq:quadric-root-equations}
 U(\zeta')r+V(\zeta')=0,
 \qquad
 -U(\zeta')r+V(\zeta')=0.
\end{equation}
Adding these equalities in \eqref{eq:quadric-root-equations} gives $V(\zeta')=0$; subtracting them
and using $r\ne0$ gives $U(\zeta')=0$.

Since $n\ge2$ and $\lambda_j>0$, the polynomial $s$ is nonzero.
Thus $\{s\ne0\}$ is a nonempty open set, and $U,V$ vanish
on a polydisc contained in it. Fixing all but one variable
and applying the one-variable polynomial identity theorem,
then repeating this argument in the remaining variables,
shows that $U=V=0$ identically.
Equation~\eqref{eq:quadric-division} therefore gives $H=Q_eS$.
Returning to the original coordinates proves the first assertion.

\medskip
\noindent
\emph{Step 2: prove relative primality.}
We first show that two quadratics $Q_e,Q_{e'}$ with a
nonconstant common factor must be proportional.

For $n\ge3$, any reducible homogeneous quadratic is a product
of two homogeneous linear forms. The symmetric matrix of
$(u\cdot\zeta)(v\cdot\zeta)$ is
\[
 \frac{u\otimes v+v\otimes u}{2}.
\]
Its image is contained in the span of $u,v$, so its rank is
at most two. Since $A_e$ has rank $n\ge3$, $Q_e$ is irreducible.
Two such irreducible quadratics sharing a nonconstant factor
must therefore be proportional.

For $n=2$, the diagonal form in \eqref{eq:quadric-diagonal}
factors as
\begin{equation}\label{eq:quadric-planar-factors}
 \lambda_1\zeta_1^2+\lambda_2\zeta_2^2
 =(\sqrt{\lambda_1}\zeta_1+i\sqrt{\lambda_2}\zeta_2)
  (\sqrt{\lambda_1}\zeta_1-i\sqrt{\lambda_2}\zeta_2).
\end{equation}
The two factors in \eqref{eq:quadric-planar-factors} are conjugate and nonproportional because
$\lambda_1,\lambda_2>0$. The real coordinate change preserves
both properties.

If a linear factor divides both $Q_e$ and $Q_{e'}$, its
conjugate also divides both because the quadratics have real
coefficients. These two nonproportional linear factors have
a product of degree two. Their product therefore agrees with
each quadratic up to a nonzero constant, so $Q_e$ and
$Q_{e'}$ are proportional.

In both cases, a common nonconstant factor gives
\begin{equation}\label{eq:quadric-proportionality}
 Q_{e'}=cQ_e,\qquad
 A_{e'}=cA_e,\qquad
 n+p-2=c(n+p-2)
\end{equation}
for some $c\ne0$. The matrix equality follows by comparing
the quadratic forms, and the last equality follows by
taking traces. Since $n+p-2>0$,
\eqref{eq:quadric-proportionality} gives $c=1$.

Now $A_{e'}=A_e$ and $p\ne2$ imply
$e'\otimes e'=e\otimes e$. Applying this matrix identity to
$e'$ yields
\[
 e'=(e\cdot e')e.
\]
Both vectors are real and have unit length, so
$e\cdot e'=\pm1$ and hence $e'=\pm e$.
A common nonconstant factor therefore forces $e'=\pm e$,
which proves the second assertion.
\end{proof}

We next recover each $P_m$ by solving a finite linear system.
The number of measured directions is allowed to increase
with $ m $.

\begin{proposition}\label{prop:infinite-directions}
For every $m\ge0$, the limiting data from any $N$ distinct
unoriented directions determine $P_m$ whenever $m<2N$.
Consequently, the data from any infinite family of distinct
unoriented directions determine $f$ uniquely.
\end{proposition}

\begin{proof}
The proof proceeds in three steps.

\medskip
\noindent
\emph{Step 1: uniqueness of the moment polynomial.}
Let $e_1,\ldots,e_N$ represent distinct unoriented directions,
and suppose that two homogeneous polynomials of degree $m$
have the same restrictions to $\{Q_{e_j}=0\}$ for every $j$.
Their difference $H$ vanishes on each quadric.
Lemma~\ref{lem:direction-quadrics} implies that every
$Q_{e_j}$ divides $H$ and that these quadratics are pairwise
relatively prime. Unique factorization therefore implies
\begin{equation}\label{eq:quadric-product-divisibility}
 \prod_{j=1}^NQ_{e_j}\ \bigm|\ H.
\end{equation}
Indeed, no irreducible factor of one quadratic occurs in
another, so divisibility by each quadratic places all the
factors of their product in $H$.
If $H\ne0$, equation~\eqref{eq:quadric-product-divisibility}
implies $\deg H\ge2N$, contrary to $m<2N$.
Thus $H=0$.

\medskip
\noindent\emph{Step 2: reconstruction by finite evaluations.}
Let $\mathcal P_m$ be the space of homogeneous polynomials
of degree $m$, and set
\begin{equation}\label{eq:moment-evaluation-space}
 d_m=\dim\mathcal P_m=\binom{n+m-1}{m},\qquad
 Z=\bigcup_{j=1}^N\{\zeta\in\C^n:Q_{e_j}(\zeta)=0\}.
\end{equation}
By {\it Step 1}, a polynomial in $\mathcal P_m$ vanishing on
the set $Z$ in \eqref{eq:moment-evaluation-space} is zero.
We use this fact to select $d_m$ independent evaluations.
If fewer than $d_m$ evaluations have been selected, their common kernel
contains a nonzero polynomial $H\in\mathcal P_m$.
Since $H$ cannot vanish on all of $Z$, choose a point
$\zeta\in Z$ with $H(\zeta)\ne0$.
Evaluation at this point is independent of the selected evaluations:
every linear combination of those evaluations vanishes on
$H$, whereas the new one does not.
Repeating this procedure produces
$\zeta^{(1)},\ldots,\zeta^{(d_m)}$.
The selection uses only the known quadrics and is independent
of the source.

Order the multi-indices with $|\beta|=m$ and write
\begin{equation}\label{eq:moment-evaluation-matrix}
 P_m(\zeta)=\sum_{|\beta|=m}c_\beta\zeta^\beta,\qquad
 \mathsf E_{k\beta}=(\zeta^{(k)})^\beta,\qquad
 y_k=P_m(\zeta^{(k)}).
\end{equation}
For each $k$, choose a direction whose quadric contains
$\zeta^{(k)}$. Equation~\eqref{eq:direction-moments}
then determines the value $y_k$ in
\eqref{eq:moment-evaluation-matrix}.
Independence of the evaluations makes the square matrix
$\mathsf E$ invertible. Combining
\eqref{eq:moment-evaluation-matrix} with
\eqref{eq:moment-coefficients} leads to
\begin{equation}\label{eq:moment-interpolation-system}
 \mathsf E c=y,\qquad
 \mu_\beta=\frac{\beta!}{m!}c_\beta.
\end{equation}
Solving \eqref{eq:moment-interpolation-system} recovers all
moments of degree $m$.

\medskip
\noindent
\emph{Step 3: recovery of the Fourier transform.}
An infinite family contains enough distinct unoriented
directions for every degree. Let
$R_\Omega=\sup_{x\in\overline\Omega}|x|$.
For real $\xi$, \eqref{eq:moment-definitions} implies
\begin{equation}\label{eq:moment-series-bound}
 \sum_{m=0}^\infty\frac{|P_m(-i\xi)|}{m!}
 \le\|f\|_{L^1(\Omega)}
       \sum_{m=0}^\infty\frac{(R_\Omega|\xi|)^m}{m!}
 =\|f\|_{L^1(\Omega)}e^{R_\Omega|\xi|}.
\end{equation}
The majorant in \eqref{eq:moment-series-bound} proves
absolute convergence, uniformly on bounded frequency sets.
The absolute exponential series under the integral is
bounded by the integrable function
$|f(x)|e^{R_\Omega|\xi|}$. Termwise integration therefore yields
\begin{equation}\label{eq:moment-fourier-series}
 \widehat{\widetilde f}(\xi)
 =\int_\Omega f(x)e^{-i\xi\cdot x}\,dx
 =\sum_{m=0}^\infty\frac{P_m(-i\xi)}{m!}.
\end{equation}
Here $\widetilde f\in L^1(\R^n)$ because $\Omega$ and $f$
are bounded. If two sources have the same data, their moment polynomials
coincide by Steps 1--2. Equation~\eqref{eq:moment-fourier-series}
then implies equality of their Fourier transforms.
Fourier injectivity in Lemma~\ref{lem:moment-fourier} below
shows that the sources agree almost everywhere in $\Omega$.
Since the sources are continuous, they agree at every interior
point and, by taking limits, on $\partial\Omega$.
\end{proof}

\subsection{Non-uniqueness with finitely many directions}

We now construct a nonzero source whose limiting data vanish
in any prescribed finite family of directions.
By linearity, this construction also produces distinct strictly positive sources
with the same data.

\begin{proposition}\label{prop:finite-leading-directions}
For every finite nonempty family of directions
$e_1,\ldots,e_N$, there are distinct strictly positive smooth
sources with identical data $D_f(e_j)$ for all $j$.
\end{proposition}

\begin{proof}

We split the proof into two steps.

\medskip
\noindent
\emph{Step 1: a common kernel element.}
Choose a nonzero nonnegative $\phi\in C_c^\infty(\Omega)$
and define
\begin{equation}\label{eq:finite-source-construction}
 g=\prod_{j=1}^N(-L_{e_j})\phi.
\end{equation}
The operators have real constant coefficients, so they commute
and preserve compact support. Thus
$g\in C_c^\infty(\Omega;\R)$.
If $g=0$, the function
$u=\prod_{j=1}^{N-1}(-L_{e_j})\phi$
would satisfy $-L_{e_N}u=0$ with zero boundary value,
by \eqref{eq:finite-source-construction}.
Uniqueness in Lemma~\ref{lem:uniform-linear} forces $u=0$.
Repeating this argument for the remaining operators would force
$\phi=0$, a contradiction.
Hence $g\ne0$.
Here and below, an empty product denotes the identity.

For each $j$, set
\begin{equation}\label{eq:finite-corrections}
 w_j=\prod_{k\ne j}(-L_{e_k})\phi,\qquad
 -L_{e_j}w_j=g,\qquad
 w_j|_{\partial\Omega}=\partial_\nu w_j|_{\partial\Omega}=0.
\end{equation}
The differential equation follows from commutativity and
\eqref{eq:finite-source-construction}; both boundary traces
vanish because $w_j$ is compactly supported in $\Omega$.
By \eqref{eq:moment-linear-problem} and
\eqref{eq:finite-corrections}, $w_j$ and $w_{g,e_j}$ solve
the same Dirichlet problem. Uniqueness in
Lemma~\ref{lem:uniform-linear} identifies $w_j$ with $w_{g,e_j}$.
Thus
\begin{equation}\label{eq:finite-kernel-data}
 D_g(e_j)=\partial_\nu w_j|_{\partial\Omega}=0,
 \qquad j=1,\ldots,N.
\end{equation}

\medskip
\noindent\emph{Step 2: strictly positive sources.}
Fix $c>0$ and choose a real $\tau\ne0$ with
$|\tau|\|g\|_\infty<\frac{c}{2}$. Set
\begin{equation}\label{eq:finite-positive-sources}
 f_1=c,\qquad f_2=c+\tau g.
\end{equation}
By \eqref{eq:finite-positive-sources}, the two sources are
smooth, distinct and bounded below by $\frac{c}{2}$.
The map $f\mapsto D_f(e)$ is linear, since it is obtained
by solving the linear problem
\eqref{eq:moment-linear-problem} and taking its normal trace.
Equations~\eqref{eq:finite-kernel-data} and
\eqref{eq:finite-positive-sources} therefore imply
\begin{equation}\label{eq:finite-equal-data}
 D_{f_2}(e_j)-D_{f_1}(e_j)=\tau D_g(e_j)=0,
 \qquad j=1,\ldots,N.
\end{equation}
This proves the proposition.
\end{proof}

The same construction proves that the degree bound in
Proposition~\ref{prop:infinite-directions} is sharp.

\begin{remark}[Sharpness for a finite family]\label{rem:finite-leading}
Let $e_1,\ldots,e_N$ represent distinct unoriented directions,
and use $\phi,g$ from \eqref{eq:finite-source-construction}.
Since $\phi$ is nonnegative and nonzero,
$\int_\Omega\phi\,dx>0$.
Compact support allows each second-order operator to be
moved from $\phi$ to a polynomial without boundary terms:
\begin{equation}\label{eq:finite-moment-pairing}
 P_m^g(\zeta)
 =\int_\Omega\phi(x)
       \left(\prod_{j=1}^N(-L_{e_j})\right)
       (\zeta\cdot x)^m\,dx.
\end{equation}
By \eqref{eq:moment-polynomial-action},
$(-L_e)(\zeta\cdot x)^m
=-m(m-1)Q_e(\zeta)(\zeta\cdot x)^{m-2}$ for $m\ge2$.
Applying this identity successively yields, for $m\ge2N$,
\begin{equation}\label{eq:finite-iterated-action}
 \left(\prod_{j=1}^N(-L_{e_j})\right)(\zeta\cdot x)^m
 =(-1)^N\frac{m!}{(m-2N)!}
       \left(\prod_{j=1}^NQ_{e_j}(\zeta)\right)
       (\zeta\cdot x)^{m-2N}.
\end{equation}
The factorial is the product
$m(m-1)\cdots(m-2N+1)$ of the successive differentiation
factors. At $m=2N$,
\eqref{eq:finite-moment-pairing}--\eqref{eq:finite-iterated-action}
reduce to
\begin{equation}\label{eq:sharp-moment}
 P_{2N}^g(\zeta)
 =(-1)^N(2N)!\left(\int_\Omega\phi\,dx\right)
                   \prod_{j=1}^NQ_{e_j}(\zeta).
\end{equation}
This polynomial is nonzero.
If $m<2N$, every term of the differential operator in
\eqref{eq:finite-moment-pairing} contains exactly $2N$
derivatives, so it annihilates $(\zeta\cdot x)^m$.
Thus $P_m^g=0$ for $m<2N$.

The sources in \eqref{eq:finite-positive-sources} have the
same data by \eqref{eq:finite-equal-data}, but
\eqref{eq:sharp-moment} shows that
$P_{2N}^{f_2}-P_{2N}^{f_1}=\tau P_{2N}^g\ne0$.
By \eqref{eq:moment-coefficients}, at least one moment of
degree $2N$ therefore differs. The bound $m<2N$ is sharp
for the limiting data. This argument does not assert
nonuniqueness for the full nonlinear measurements at finite
amplitude.
\end{remark}

\subsection{Fourier inversion and reconstruction at the boundary}

The moments determine the Fourier transform of the zero extension.
We now establish the injectivity of the Fourier transform and the convolution formula used
to recover the source. The argument requires only $L^1$ integrability
of the zero extension and does not use its regularity at the boundary.

\begin{lemma}\label{lem:moment-fourier}
Let $h\in L^1(\R^n)$. If $\widehat h=0$, then $h=0$ almost
everywhere. If $K$ is a Schwartz function with compactly supported
Fourier transform, then
\begin{equation}\label{eq:kernel-fourier-identity}
 (K*h)(x)=\frac{1}{(2\pi)^n}
    \int_{\R^n}e^{ix\cdot\xi}\widehat K(\xi)\widehat h(\xi)\,d\xi,
 \qquad x\in\R^n.
\end{equation}
Moreover, for $\psi\in C_c^\infty(\R^n)$, the function
\begin{equation}\label{eq:fourier-cutoff-inverse}
 \phi(x)=\frac{1}{(2\pi)^n}
          \int_{\R^n}e^{ix\cdot\xi}\psi(\xi)\,d\xi
\end{equation}
is Schwartz and satisfies $\widehat\phi=\psi$.
\end{lemma}

\begin{proof}

We divide the proof into the following three steps.

\medskip
\noindent
\emph{Step 1: Gaussian regularization and injectivity.}
For $t>0$, define
\begin{equation}\label{eq:gauss-kernel-definition}
 G_t(x)=\frac{1}{(4\pi t)^{\frac{n}{2}}}
                  e^{-\frac{|x|^2}{4t}}.
\end{equation}
We first compute the Gaussian integral directly. For
$J_t(s)=\int_\R e^{-t\eta^2+is\eta}\,d\eta$, differentiation under
the integral is justified by $|\eta|e^{-t\eta^2}\in L^1(\R)$.
Integration by parts, with vanishing boundary terms, yields
\begin{equation}\label{eq:gauss-ode}
 \begin{aligned}
 J_t'(s)
 &=i\int_\R\eta e^{-t\eta^2}e^{is\eta}\,d\eta\\
 &=-\frac{i}{2t}\int_\R
       \frac{d}{d\eta}(e^{-t\eta^2})e^{is\eta}\,d\eta
 =-\frac{s}{2t}J_t(s).
 \end{aligned}
\end{equation}
By Tonelli's theorem and polar coordinates,
\begin{equation}\label{eq:gauss-initial-value}
 J_t(0)^2
 =\int_{\R^2}e^{-t(x^2+y^2)}\,dx\,dy
 =2\pi\int_0^\infty r e^{-tr^2}\,dr
 =\frac{\pi}{t}.
\end{equation}
Since $J_t(0)>0$, solving \eqref{eq:gauss-ode} with the initial
value from \eqref{eq:gauss-initial-value} yields
$J_t(s)=\sqrt{\frac{\pi}{t}}e^{-\frac{s^2}{4t}}$.
Taking products over the coordinates and using
\eqref{eq:gauss-kernel-definition}, we obtain
\begin{equation}\label{eq:gauss-representation}
 \int_{\R^n}G_t(x)\,dx=1,\qquad
 G_t(x)=\frac{1}{(2\pi)^n}
        \int_{\R^n}e^{ix\cdot\xi}e^{-t|\xi|^2}\,d\xi.
\end{equation}
Substitute \eqref{eq:gauss-representation} into $G_t*h$.
The double integral is absolutely convergent because
$\|h\|_1\int e^{-t|\xi|^2}\,d\xi<\infty$.
Fubini's theorem then yields
\begin{equation}\label{eq:gaussian-fourier-identity}
 (G_t*h)(x)=\frac{1}{(2\pi)^n}
       \int_{\R^n}e^{ix\cdot\xi}e^{-t|\xi|^2}
                         \widehat h(\xi)\,d\xi.
\end{equation}

We next prove $G_t*h\to h$ in $L^1$ as $t\to 0$.
Given $\varepsilon>0$, choose $g\in C_c(\R^n)$ with
$\|h-g\|_1<\frac{\varepsilon}{4}$, using the density of
$C_c(\R^n)$ in $L^1(\R^n)$. If $\supp g\subset B_R(0)$ and
$|y|<1$, then
\begin{equation}\label{eq:fourier-translation-estimate}
 \begin{aligned}
 \|h(\cdot-y)-h\|_1
 &\le2\|h-g\|_1+\|g(\cdot-y)-g\|_1,\\
 \|g(\cdot-y)-g\|_1
 &\le |B_{R+1}(0)|\,
           \sup_x|g(x-y)-g(x)|.
 \end{aligned}
\end{equation}
By uniform continuity of $g$ and \eqref{eq:fourier-translation-estimate},
we may choose $r\in(0,1)$ such that
$\|h(\cdot-y)-h\|_1<\varepsilon$ for $|y|<r$.
By \eqref{eq:gauss-kernel-definition} and the change of variables
$y=\sqrt t\,z$,
\begin{equation}\label{eq:gauss-tail}
 \int_{|y|\ge r}G_t(y)\,dy
 =\int_{|z|\ge\frac{r}{\sqrt t}}G_1(z)\,dz
 \longrightarrow0\qquad(t \to 0).
\end{equation}
Using the unit mass in \eqref{eq:gauss-representation} and Tonelli's
theorem, we have
\begin{equation}\label{eq:gauss-lone-approximation}
 \begin{aligned}
 \|G_t*h-h\|_1
 &\le\int_{\R^n}G_t(y)\|h(\cdot-y)-h\|_1\,dy\\
 &\le\varepsilon
       +2\|h\|_1\int_{|y|\ge r}G_t(y)\,dy.
 \end{aligned}
\end{equation}
Equations~\eqref{eq:gauss-tail} and \eqref{eq:gauss-lone-approximation},
followed by $\varepsilon\to 0$, prove the asserted $L^1$
convergence. If $\widehat h=0$, \eqref{eq:gaussian-fourier-identity}
implies $G_t*h=0$ for every $t>0$. The convergence then implies
$h=0$ almost everywhere.

\medskip
\noindent
\emph{Step 2: the convolution formula.}
For any bounded uniformly continuous function $u$, the same
unit-mass identity in \eqref{eq:gauss-representation} yields
\begin{equation}\label{eq:gauss-uniform-approximation}
 \|G_t*u-u\|_\infty
 \le\sup_{|y|<r}\|u(\cdot-y)-u\|_\infty
       +2\|u\|_\infty\int_{|y|\ge r}G_t(y)\,dy.
\end{equation}
First choose $r$ by uniform continuity, and then let $t\to 0$.
Equations~\eqref{eq:gauss-uniform-approximation} and
\eqref{eq:gauss-tail} show that $G_t*u\to u$ uniformly.
In particular, this holds for the Schwartz function $K$.

Apply \eqref{eq:gaussian-fourier-identity} with $h=K$.
Its left-hand side converges uniformly to $K$. Also
$|\widehat K(\xi)|\le\|K\|_1$, and the assumed compact support
ensures $\widehat K\in L^1$. Dominated convergence on the right yields
\begin{equation}\label{eq:fourier-kernel-inversion}
 K(x)=\frac{1}{(2\pi)^n}
       \int_{\R^n}e^{ix\cdot\xi}\widehat K(\xi)\,d\xi,
 \qquad x\in\R^n.
\end{equation}
Substituting \eqref{eq:fourier-kernel-inversion} into $K*h$ produces
an absolutely convergent double integral, since
$\|h\|_1\|\widehat K\|_1<\infty$.
Fubini's theorem identifies the inner integral as $\widehat h(\xi)$
and proves \eqref{eq:kernel-fourier-identity} for every $x$.

\medskip
\noindent
\emph{Step 3: inverse transforms of smooth cutoffs.}
Let $\phi$ be defined by \eqref{eq:fourier-cutoff-inverse}.
Differentiation under that integral is valid because
$(i\xi)^\beta\psi(\xi)$ has compact support. Integration by parts
in $\xi$, with no boundary terms, leads to
\begin{equation}\label{eq:fourier-cutoff-decay}
 (1+|x|^2)^N\partial_x^\beta\phi(x)
 =\frac{1}{(2\pi)^n}\int_{\R^n}e^{ix\cdot\xi}
       (1-\Delta_\xi)^N\bigl((i\xi)^\beta\psi(\xi)\bigr)\,d\xi.
\end{equation}
For every multi-index $\beta$ and integer $N\ge0$, the integrand
on the right is smooth with compact support. Its $L^1$ norm bounds
the right-hand side uniformly in $x$. Thus \eqref{eq:fourier-cutoff-decay}
proves that $\phi$ is Schwartz; in particular, $\phi\in L^1$.

For $t>0$, substitute \eqref{eq:fourier-cutoff-inverse} into the
Gaussian-regularized Fourier integral of $\phi$. The use of Fubini's theorem is justified
by $\|\psi\|_1\int e^{-t|x|^2}\,dx<\infty$.
Using the Gaussian formula \eqref{eq:gauss-representation}, we obtain
\begin{equation}\label{eq:fourier-cutoff-regularization}
 \begin{aligned}
 \int_{\R^n}e^{-ix\cdot\eta}e^{-t|x|^2}\phi(x)\,dx
 &=\frac{1}{(2\pi)^n}\int_{\R^n}\psi(\xi)
       \left(\int_{\R^n}e^{-t|x|^2}e^{ix\cdot(\xi-\eta)}\,dx\right)d\xi\\
 &=\int_{\R^n}G_t(\eta-\xi)\psi(\xi)\,d\xi.
 \end{aligned}
\end{equation}
Here $G_t(\xi-\eta)=G_t(\eta-\xi)$ by
\eqref{eq:gauss-kernel-definition}. In
\eqref{eq:fourier-cutoff-regularization}, the left-hand side
converges to $\widehat\phi(\eta)$ by dominated convergence,
since $\phi\in L^1$.
The right-hand side tends to $\psi(\eta)$ by
\eqref{eq:gauss-uniform-approximation}, since $\psi$ is bounded
and uniformly continuous. Hence $\widehat\phi=\psi$.
\end{proof}

We now choose a nonnegative kernel with compact Fourier support.
Fix a nonzero nonnegative function
$\psi\in C_c^\infty(B_{\frac{1}{2}}(0))$, depending only on $n$, and set
\begin{equation}\label{eq:kernel-definition}
 \phi(x)=\frac{1}{(2\pi)^n}\int_{\R^n}e^{ix\cdot\xi}\psi(\xi)\,d\xi,
 \qquad
 c_\phi=\int_{\R^n}|\phi|^2\,dx,\qquad
 K(x)=\frac{|\phi(x)|^2}{c_\phi}.
\end{equation}
Lemma~\ref{lem:moment-fourier} shows that $\phi$ is Schwartz and
$\widehat\phi=\psi$. Since
$\phi(0)=\frac{1}{(2\pi)^n}\int_{\R^n}\psi\,d\xi>0$,
we have $0<c_\phi<\infty$. Products of Schwartz functions are
Schwartz, so $K$ is a nonnegative Schwartz function with
$\int_{\R^n}K\,dx=1$ and $K(0)>0$.

To determine its Fourier support, substitute the formula for
$\phi$ in \eqref{eq:kernel-definition} into one factor of
$|\phi|^2$. By Fubini's theorem,
\begin{equation}\label{eq:kernel-product-transform}
 \begin{aligned}
 \widehat K(\xi)
 &=\frac{1}{(2\pi)^nc_\phi}
   \int_{\R^n}\psi(\eta)
       \left(\int_{\R^n}e^{-ix\cdot(\xi-\eta)}
                    \overline{\phi(x)}\,dx\right)d\eta\\
 &=\frac{1}{(2\pi)^nc_\phi}
   \int_{\R^n}\psi(\eta)\overline{\psi(\eta-\xi)}\,d\eta.
 \end{aligned}
\end{equation}
Before interchanging the order of integration, the integral of the absolute value is bounded by
$\|\psi\|_{L^1}\|\phi\|_{L^1}$, apart from the fixed prefactor.
The last integrand in \eqref{eq:kernel-product-transform} vanishes
unless $\eta,\eta-\xi\in B_{\frac{1}{2}}(0)$, which requires
$|\xi|<1$. Together with $K\ge0$ and $\int K=1$, this proves
\begin{equation}\label{eq:kernel-properties}
 \supp\widehat K\subset\overline{B_1(0)},\qquad
 |\widehat K(\xi)|\le1,\qquad \xi\in\R^n.
\end{equation}
By continuity and $K(0)>0$, choose $r,k_0>0$ such that
\begin{equation}\label{eq:kernel-local-positivity}
 K(z)\ge k_0\qquad\text{for }|z|\le r.
\end{equation}
For $T\ge1$, define $K_T(x)=T^nK(Tx)$. A change of variables and
\eqref{eq:kernel-properties} yield
\begin{equation}\label{eq:kernel-scaling}
 \widehat K_T(\xi)=\widehat K\left(\frac{\xi}{T}\right),
 \qquad
 \supp\widehat K_T\subset\overline{B_T(0)},\qquad
 |\widehat K_T(\xi)|\le1.
\end{equation}

The zero extension of $f$ may jump at $\partial\Omega$.
We therefore normalize the convolution by the same convolution
of the domain indicator:
\begin{equation}\label{eq:normalized-average}
 d_T(x)=(K_T*\mathbf1_\Omega)(x),\qquad
 S_Tf(x)=\frac{(K_T*\widetilde f)(x)}{d_T(x)},
 \qquad x\in\overline\Omega,\quad T\ge1.
\end{equation}
For every $x\in\overline\Omega$, the set
$\Omega\cap B_{\frac{r}{T}}(x)$ is nonempty and open, hence has
positive measure. Thus \eqref{eq:kernel-local-positivity} implies
\begin{equation}\label{eq:average-positive}
 d_T(x)\ge
 k_0T^n\bigl|\Omega\cap B_{\frac{r}{T}}(x)\bigr|>0.
\end{equation}
In particular, \eqref{eq:normalized-average} is well defined.
Both convolutions are continuous by dominated convergence,
so $S_Tf\in C(\overline\Omega)$ whenever $f\in C(\overline\Omega)$.
The next lemma establishes a lower bound for $d_T$ independent of $x$ and
$T$ and controls the approximation error up to the boundary.

\begin{lemma}\label{lem:normalized-average}
There exist $d_0>0$ and $T_0\ge1$, depending only on $K$ and
$\Omega$, such that
\begin{equation}\label{eq:average-denominator-bound}
 d_T(x)\ge d_0,\qquad x\in\overline\Omega,\quad T\ge T_0.
\end{equation}
For every $f\in C^\alpha(\overline\Omega)$ and $T\ge T_0$,
\begin{equation}\label{eq:average-error}
 \|S_Tf-f\|_{C^0(\overline\Omega)}
 \le\frac{C\|f\|_{C^\alpha(\overline\Omega)}}{T^\alpha},
\end{equation}
where $C$ depends only on $K,\Omega,\alpha$.
\end{lemma}

\begin{proof}
\emph{Step 1: a uniform volume bound.}
Choose finitely many $C^1$ graph charts whose smaller
neighborhoods still cover the compact boundary.
The smaller neighborhoods have positive distances from the
edges of their charts, and the graph gradients have a common
bound. Consequently, there are $a>0$ and $L\ge0$ such that,
for each $y\in\partial\Omega$, an orthogonal map $O_y$ and a
function $g_y$ on $B_a^{n-1}(0)$ satisfy
\begin{equation}\label{eq:domain-graph}
 \begin{gathered}
 g_y(0)=0,\qquad |g_y(z')|\le L|z'|,\\
 y+O_y(z',t)\in\Omega
 \quad\Longleftrightarrow\quad t>g_y(z'),
 \qquad |z'|<a,\quad |t|<a.
 \end{gathered}
\end{equation}
Here the last coordinate is chosen to point into $\Omega$.
To obtain charts centered at every $y$, translate a chart from
the finite cover: its graph becomes
$g_j(y'+z')-g_j(y')$. The common radius $a$ is chosen smaller
than all chart margins; the inequality in
\eqref{eq:domain-graph} follows from the gradient bound.

For $0<s\le a$, consider
\begin{equation}\label{eq:domain-cone}
 \mathcal C_s=
 \left\{(z',t):0<t<\frac{s}{2},\quad
                   |z'|<\frac{t}{L+1}\right\}.
\end{equation}
For $(z',t)\in\mathcal C_s$, \eqref{eq:domain-cone} implies
$g_y(z')\le L|z'|<t$ and
$|(z',t)|\le\sqrt{2}\,t<s$.
Equation~\eqref{eq:domain-graph} therefore ensures
$y+O_y\mathcal C_s\subset\Omega\cap B_s(y)$.
Writing $\omega_j$ for the volume of the unit ball in $\R^j$,
we obtain
\begin{equation}\label{eq:domain-boundary-density}
 \begin{aligned}
 |\Omega\cap B_s(y)|
 &\ge|\mathcal C_s|
 =\frac{\omega_{n-1}}{(L+1)^{n-1}}
       \int_0^{\frac{s}{2}}t^{n-1}\,dt\\
 &=c_b s^n,\qquad
 c_b=\frac{\omega_{n-1}}{n\,2^n(L+1)^{n-1}},
 \qquad y\in\partial\Omega,\quad 0<s\le a.
 \end{aligned}
\end{equation}

Now let $x\in\overline\Omega$ and $0<s\le a$.
If $\operatorname{dist}(x,\partial\Omega)\ge\frac{s}{2}$,
then $B_{\frac{s}{2}}(x)\subset\Omega$.
Otherwise, compactness of $\partial\Omega$ guarantees a nearest
boundary point $y$ with $|x-y|<\frac{s}{2}$.
In this case,
$B_{\frac{s}{2}}(y)\subset B_s(x)$, and
\eqref{eq:domain-boundary-density} applies with radius
$\frac{s}{2}$. The two cases yield
\begin{equation}\label{eq:domain-volume-density}
 |\Omega\cap B_s(x)|\ge c_\Omega s^n,\qquad
 c_\Omega=\frac{\min\{\omega_n,c_b\}}{2^n},
 \qquad x\in\overline\Omega,\quad 0<s\le a.
\end{equation}
Choose $T_0\ge1$ so that $\frac{r}{T_0}\le a$.
Combining \eqref{eq:average-positive} with
\eqref{eq:domain-volume-density}, for $T\ge T_0$ we find
$d_T(x)\ge k_0c_\Omega r^n$ uniformly on $\overline\Omega$.
This proves \eqref{eq:average-denominator-bound} with
$d_0=k_0c_\Omega r^n>0$.

\medskip
\noindent\emph{Step 2: the approximation error.}
By \eqref{eq:normalized-average},
\begin{equation}\label{eq:average-difference}
 S_Tf(x)-f(x)
 =\frac{1}{d_T(x)}
   \int_\Omega K_T(x-y)\bigl(f(y)-f(x)\bigr)\,dy,
 \qquad x\in\overline\Omega.
\end{equation}
Using $K\ge0$, \eqref{eq:average-denominator-bound}, and
H\"older continuity in \eqref{eq:average-difference}, we obtain
\begin{equation}\label{eq:average-pointwise-error}
 \begin{aligned}
 |S_Tf(x)-f(x)|
 &\le\frac{\|f\|_{C^\alpha(\overline\Omega)}}{d_0}
       \int_\Omega K_T(x-y)|x-y|^\alpha\,dy\\
 &\le\frac{\|f\|_{C^\alpha(\overline\Omega)}}{d_0T^\alpha}
       \int_{\R^n}K(z)|z|^\alpha\,dz .
 \end{aligned}
\end{equation}
The last integral is finite because $K$ is Schwartz.
Taking the supremum over $x\in\overline\Omega$ in
\eqref{eq:average-pointwise-error} proves \eqref{eq:average-error}.
\end{proof}

It remains to express $S_Tf$ in terms of the recovered Fourier
transform. The function $K_T$ is Schwartz and has compact
Fourier support by \eqref{eq:kernel-scaling}.
Since $\widetilde f\in L^1(\R^n)$, we may apply
\eqref{eq:kernel-fourier-identity} and divide by $d_T$ to obtain
\begin{equation}\label{eq:average-fourier-formula}
 S_Tf(x)=\frac{1}{(2\pi)^n d_T(x)}
   \int_{\R^n}e^{ix\cdot\xi}
       \widehat K\left(\frac{\xi}{T}\right)
       \widehat{\widetilde f}(\xi)\,d\xi,
 \qquad x\in\overline\Omega.
\end{equation}
This integral is absolutely convergent.
Indeed, \eqref{eq:kernel-scaling} restricts it to
$\overline{B_T(0)}$, and its integrand has absolute value at most
$\|\widetilde f\|_{L^1(\R^n)}=\|f\|_{L^1(\Omega)}$.
The denominator is positive by \eqref{eq:average-positive}
and is determined by the known domain and the fixed kernel.
Combining \eqref{eq:average-fourier-formula} with
\eqref{eq:average-error}, we obtain
\begin{equation}\label{eq:regularized-reconstruction}
 f(x)=\lim_{T\to\infty}\frac{1}{(2\pi)^n d_T(x)}
   \int_{\R^n}e^{ix\cdot\xi}
       \widehat K\left(\frac{\xi}{T}\right)
       \widehat{\widetilde f}(\xi)\,d\xi,
 \qquad x\in\overline\Omega,
\end{equation}
with uniform convergence on $\overline\Omega$.

\vspace{2mm}

Combining Proposition~\ref{prop:infinite-directions} with the
reconstruction formula \eqref{eq:regularized-reconstruction},
we now prove Theorem~\ref{thm:recovery}.

\begin{proof}[Proof of Theorem~\ref{thm:recovery}]
For each $m\ge0$, select $N$ distinct unoriented directions
from $E$ such that $m<2N$.
By Proposition~\ref{prop:infinite-directions}, the data determine
$P_m$ through a finite linear system. The coefficients of this polynomial then
determine all moments of degree $m$ via
\eqref{eq:moment-coefficients}.

Since $m$ is arbitrary, \eqref{eq:moment-fourier-series}
determines $\widehat{\widetilde f}$ on $\R^n$.
Substituting this transform into
\eqref{eq:regularized-reconstruction} yields approximations
converging uniformly to $f$ on $\overline\Omega$.

If two sources have the same data on $E$, their moment
polynomials and Fourier transforms coincide. The reconstruction
formula therefore produces the same approximations for both
sources. Passing to the uniform limit proves that the sources
agree on $\overline\Omega$.
\end{proof}

\vspace{4mm}

\section{Proofs of Theorems~\ref{thm:stability}--\ref{thm:optimal-stability},
and Corollary~\ref{cor:finite-amplitude}}\label{sec:stability}

In this section, we assume $p\ne2$ and use measurements in all
directions. We first recover directional moments from angular
Fourier coefficients of the data. We then estimate the Fourier
transform of a source difference. Combining this estimate with the
normalized averages from Section~\ref{sec:direction-recovery},
we prove Theorem~\ref{thm:stability} and
Corollary~\ref{cor:finite-amplitude}. We conclude by constructing
sources with exponentially small data in every direction to prove
the optimality result in Theorem~\ref{thm:optimal-stability}.

\subsection{Angular reconstruction}

Fix a unit vector $\omega\in\R^n$. Since $n\ge2$, we may choose
a unit vector $\eta\perp\omega$. Set
\[
 e_\theta=\cos\theta\,\omega+\sin\theta\,\eta,
 \qquad
 e_\theta^\perp=-\sin\theta\,\omega+\cos\theta\,\eta,
 \qquad 0\le\theta\le2\pi.
\]
These vectors form an orthonormal basis of the chosen plane. Define
\[
 k=\sqrt{p-1},\qquad
 c_\pm=\frac{1\pm k}{2},\qquad
 \zeta_\theta=e_\theta+ik e_\theta^\perp.
\]
The vectors $e_\theta$ and $e_\theta^\perp$ are eigenvectors of
$A_{e_\theta}$ with eigenvalues $p-1$ and $1$, respectively. Hence
\[
 Q_{e_\theta}(\zeta_\theta)
 =\zeta_\theta\cdot A_{e_\theta}\zeta_\theta
 =(p-1)-k^2=0.
\]
Thus $(\zeta_\theta\cdot x)^m$ is $L_{e_\theta}$-harmonic for every
integer $m\ge0$. By \eqref{eq:direction-moments}, the boundary data
determine
\begin{equation}\label{eq:angular-data}
 \begin{aligned}
 M_m^f(\theta)
 &=\int_\Omega f(x)(\zeta_\theta\cdot x)^m\,dx\\
 &=-\int_{\partial\Omega}
       (\nu\cdot A_{e_\theta}\nu)
       D_f(e_\theta)(x)(\zeta_\theta\cdot x)^m\,dS(x).
 \end{aligned}
\end{equation}
This is a continuous, $2\pi$-periodic function. Its Fourier
coefficients are
\[
 \mathfrak m^f_{m,l}
 =\frac{1}{2\pi}\int_0^{2\pi}
       M_m^f(\theta)e^{-il\theta}\,d\theta,
 \qquad l\in\mathbb Z.
\]
These coefficients are well defined from the unoriented data.
Indeed, $D_f(e_{\theta+\pi})=D_f(e_\theta)$ and
$\zeta_{\theta+\pi}=-\zeta_\theta$, so
\[
 M_m^f(\theta+\pi)=(-1)^mM_m^f(\theta).
\]

The angular Fourier coefficients separate the mixed moments in
this plane. The next proposition expresses the moments in the
direction $\omega$ in terms of these coefficients and estimates
the effect of data errors on the Fourier transform.

\begin{proposition}\label{prop:angular}
Let $f\in\mathcal F_\alpha$. For every unit vector $\omega$ and
integer $m\ge0$,
\begin{equation}\label{eq:angular-inversion}
 a_m^f(\omega):=\int_\Omega f(x)(\omega\cdot x)^m\,dx
 =\frac{1}{2^m}\sum_{j=0}^m
       \frac{\mathfrak m^f_{m,m-2j}}{c_+^jc_-^{m-j}}.
\end{equation}
Consequently,
\begin{equation}\label{eq:fourier-reconstruction}
 \widehat{\widetilde f}(\tau\omega)
 =\sum_{m=0}^\infty
       \frac{(-i\tau)^m}{m!}a_m^f(\omega),
 \qquad \tau\in\R.
\end{equation}
For $f_1,f_2\in\mathcal F_\alpha$, let $\delta$ be the data
discrepancy in Theorem~\ref{thm:stability}. There are constants
$C,b>0$, depending only on $\Omega,n,p$, such that
\begin{equation}\label{eq:fourier-bound}
 \bigl|\widehat{\widetilde f_1}(\xi)
       -\widehat{\widetilde f_2}(\xi)\bigr|
 \le C\delta e^{b|\xi|},
 \qquad \xi\in\R^n.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: compute the angular Fourier coefficients.}
Write $X=\omega\cdot x$ and $Y=\eta\cdot x$. Then
\[
 \begin{aligned}
 \zeta_\theta\cdot x
 &=X(\cos\theta-ik\sin\theta)
       +Y(\sin\theta+ik\cos\theta)\\
 &=c_+e^{-i\theta}(X+iY)
       +c_-e^{i\theta}(X-iY).
 \end{aligned}
\]
For $0\le j\le m$, set
\[
 B_{m,j}^f
 =\int_\Omega f(x)(X+iY)^j(X-iY)^{m-j}\,dx.
\]
After integration, the binomial expansion takes the form
\[
 M_m^f(\theta)
 =\sum_{j=0}^m
       \binom{m}{j}c_+^jc_-^{m-j}
       B_{m,j}^f e^{i(m-2j)\theta}.
\]
The frequencies $m-2j$ are distinct. Using the orthogonality identity
\[
 \frac{1}{2\pi}\int_0^{2\pi}e^{i(r-l)\theta}\,d\theta
 =
 \begin{cases}
  1,&r=l,\\
  0,&r\ne l
 \end{cases}
\]
we find
\[
 \mathfrak m^f_{m,m-2j}
 =\binom{m}{j}c_+^jc_-^{m-j}B_{m,j}^f,
 \qquad 0\le j\le m.
\]
All other Fourier coefficients vanish.

\emph{Step 2: recover the directional moments.}
Since $p>1$ and $p\ne2$, we have $c_+>0$ and $c_-\ne0$.
The preceding identities can therefore be solved for $B_{m,j}^f$.
Using
\[
 X^m
 =\frac{1}{2^m}\bigl((X+iY)+(X-iY)\bigr)^m
 =\frac{1}{2^m}\sum_{j=0}^m
       \binom{m}{j}(X+iY)^j(X-iY)^{m-j},
\]
we obtain
\[
 \begin{aligned}
 a_m^f(\omega)
 &=\frac{1}{2^m}\sum_{j=0}^m
       \binom{m}{j}B_{m,j}^f\\
 &=\frac{1}{2^m}\sum_{j=0}^m
       \frac{\mathfrak m^f_{m,m-2j}}{c_+^jc_-^{m-j}}.
 \end{aligned}
\]
Formula~\eqref{eq:angular-inversion} follows, including the case $m=0$.

\emph{Step 3: recover the Fourier transform.}
Let
\[
 D=\max\left\{1,\sup_{x\in\overline\Omega}|x|\right\}.
\]
The directional moments satisfy
\[
 |a_m^f(\omega)|\le\|f\|_{L^1(\Omega)}D^m,
\]
and therefore
\[
 \sum_{m=0}^\infty
       \frac{|\tau|^m}{m!}|a_m^f(\omega)|
 \le\|f\|_{L^1(\Omega)}e^{D|\tau|}.
\]
The series therefore converges absolutely and uniformly
for $\tau$ in bounded intervals and all unit vectors $\omega$.
Moreover,
\[
 |f(x)|\sum_{m=0}^\infty
       \frac{|\tau\,\omega\cdot x|^m}{m!}
 \le |f(x)|e^{D|\tau|}.
\]
The right-hand side is integrable on $\Omega$. Termwise integration
of the exponential series therefore establishes
\eqref{eq:fourier-reconstruction}:
\[
 \begin{aligned}
 \widehat{\widetilde f}(\tau\omega)
 &=\int_\Omega f(x)e^{-i\tau\omega\cdot x}\,dx\\
 &=\sum_{m=0}^\infty
       \frac{(-i\tau)^m}{m!}
       \int_\Omega f(x)(\omega\cdot x)^m\,dx.
 \end{aligned}
\]

\emph{Step 4: estimate the effect of data errors.}
Set $\rho=f_1-f_2$. The zero Dirichlet problem
$-L_ew=f$ is linear in $f$. Thus
\[
 D_\rho(e)=D_{f_1}(e)-D_{f_2}(e),
 \qquad
 \sup_{|e|=1}\|D_\rho(e)\|_{C^0(\partial\Omega)}=\delta.
\]
Let $S_\Omega$ denote the surface measure of $\partial\Omega$.
Since
\[
 0<\nu\cdot A_{e_\theta}\nu
 \le\Lambda_*=\max\{1,p-1\},
 \qquad
 |\zeta_\theta|=\sqrt{1+k^2}=\sqrt p,
\]
we have $|\zeta_\theta\cdot x|\le D\sqrt p$ on $\overline\Omega$.
The boundary representation \eqref{eq:angular-data} yields
\[
 |M_m^\rho(\theta)|
 \le S_\Omega\Lambda_*\delta(D\sqrt p)^m.
\]
Each angular Fourier coefficient consequently satisfies
\[
 |\mathfrak m^\rho_{m,l}|
 \le\frac{1}{2\pi}\int_0^{2\pi}
       |M_m^\rho(\theta)|\,d\theta
 \le S_\Omega\Lambda_*\delta(D\sqrt p)^m.
\]
These estimates are independent of the choices of $\omega$ and
$\eta$.

Set
\[
 \gamma=\frac{|c_-|}{c_+}.
\]
The inequality $0<|1-k|<1+k$ implies $0<\gamma<1$. Hence
\[
 \begin{aligned}
 \sum_{j=0}^m\frac{1}{c_+^j|c_-|^{m-j}}
 &=\frac{1}{|c_-|^m}\sum_{j=0}^m\gamma^j\\
 &=\frac{1-\gamma^{m+1}}{(1-\gamma)|c_-|^m}
 \le\frac{1}{(1-\gamma)|c_-|^m}.
 \end{aligned}
\]
Substitution into \eqref{eq:angular-inversion} bounds the directional moments:
\[
 |a_m^\rho(\omega)|
 \le\frac{S_\Omega\Lambda_*}{1-\gamma}\,
       \delta\left(\frac{D\sqrt p}{2|c_-|}\right)^m.
\]
Define
\[
 C=\frac{S_\Omega\Lambda_*}{1-\gamma},
 \qquad
 b=\frac{D\sqrt p}{2|c_-|}.
\]
Both constants are positive and depend only on $\Omega,n,p$.
Inserting this moment bound into \eqref{eq:fourier-reconstruction}, we obtain
\[
 \begin{aligned}
 |\widehat{\widetilde\rho}(\tau\omega)|
 &\le\sum_{m=0}^\infty
       \frac{|\tau|^m}{m!}|a_m^\rho(\omega)|\\
 &\le C\delta\sum_{m=0}^\infty
       \frac{(b|\tau|)^m}{m!}
 =C\delta e^{b|\tau|}.
 \end{aligned}
\]
For $\xi\ne0$, the choices $\tau=|\xi|$ and
$\omega=\frac{\xi}{|\xi|}$ establish \eqref{eq:fourier-bound}.
At $\xi=0$, take $\tau=0$ and any unit vector $\omega$.
\end{proof}

\begin{remark}\label{rem:auxiliary}
For each $\omega$, the auxiliary unit vector $\eta\perp\omega$
may be chosen freely. Although the intermediate coefficients
depend on $\eta$, formula \eqref{eq:angular-inversion} recovers
the same directional moment for every choice. The estimates are
also uniform in $\eta$, so the construction applies in every
dimension $n\ge2$.

As $p\to2$, the factor $c_-$ tends to zero and the constants in
the inversion estimate deteriorate. At $p=2$, division by $c_-$
is impossible, so this reconstruction does not apply to the
Poisson equation.
\end{remark}

\subsection{Stability estimates}

To pass from the Fourier estimate to stability in $C^0$, we use
the normalized averages. The approximation error decreases with
the frequency cutoff, while the contribution from the data error
grows. A logarithmic choice of cutoff controls both terms.

\begin{proof}[{\bf Proof of Theorem~\ref{thm:stability}}]

The proof proceeds in two steps.

\medskip
\noindent
\emph{Step 1: estimate the source difference.}
Let $\rho=f_1-f_2$. Then
\[
 \|\rho\|_{C^\alpha(\overline\Omega)}\le2M.
\]
Let $K_T,d_T,S_T$ be as in \eqref{eq:normalized-average}.
Since $\widetilde\rho\in L^1(\R^n)$, the convolution formula
\eqref{eq:kernel-fourier-identity} reads
\[
 (K_T*\widetilde\rho)(x)
 =\frac{1}{(2\pi)^n}\int_{\R^n}
       e^{ix\cdot\xi}
       \widehat K\left(\frac{\xi}{T}\right)
       \widehat{\widetilde\rho}(\xi)\,d\xi.
\]
This integral is absolutely convergent: its integrand vanishes
outside $\overline{B_T(0)}$, and
$|\widehat{\widetilde\rho}|\le\|\widetilde\rho\|_{L^1}$.
Also,
\[
 \|\widehat K\|_\infty\le\|K\|_{L^1}=1.
\]
Applying \eqref{eq:fourier-bound} to the integrand, we obtain
\[
 \begin{aligned}
 \|K_T*\widetilde\rho\|_{L^\infty(\R^n)}
 &\le\frac{1}{(2\pi)^n}
       \int_{|\xi|\le T}
       |\widehat{\widetilde\rho}(\xi)|\,d\xi\\
 &\le\frac{C\delta}{(2\pi)^n}
       \int_{|\xi|\le T}e^{b|\xi|}\,d\xi\\
 &\le C\delta T^ne^{bT}.
 \end{aligned}
\]
The last inequality uses $|B_T(0)|=|B_1(0)|T^n$.

For $T\ge T_0$, Lemma~\ref{lem:normalized-average} ensures
\[
 d_T\ge d_0>0
 \quad\text{on }\overline\Omega,
 \qquad
 \|S_T\rho-\rho\|_{C^0(\overline\Omega)}
 \le CM T^{-\alpha}.
\]
The identity $S_T\rho=\frac{K_T*\widetilde\rho}{d_T}$ and the triangle inequality imply
\[
 \begin{aligned}
 \|\rho\|_{C^0(\overline\Omega)}
 &\le\|\rho-S_T\rho\|_{C^0(\overline\Omega)}
       +\|S_T\rho\|_{C^0(\overline\Omega)}\\
 &\le CM T^{-\alpha}
       +\frac{1}{d_0}
        \|K_T*\widetilde\rho\|_{L^\infty(\R^n)}.
 \end{aligned}
\]
Hence
\begin{equation}\label{eq:balance}
 \|\rho\|_{C^0(\overline\Omega)}
 \le CM T^{-\alpha}+C\delta T^ne^{bT},
 \qquad T\ge T_0.
\end{equation}
The approximation estimate uses the H\"older continuity of $\rho$
on $\overline\Omega$.

\medskip
\noindent
\emph{Step 2: choose the frequency cutoff.}
If $\delta=0$, equation~\eqref{eq:balance} implies $\rho=0$
upon letting $T\to\infty$.

Suppose $0<\delta\le\delta_0$, and set
\[
 L=\log\frac{1}{\delta},
 \qquad
 T=\frac{L}{2b}.
\]
Choose $\delta_0\in(0,e^{-1})$ sufficiently small that
\[
 \log\frac{1}{\delta_0}\ge2bT_0.
\]
Then $L>1$ and $T\ge T_0$, so \eqref{eq:balance} applies. Moreover,
\[
 \delta e^{bT}
 =e^{-L}e^{\frac{L}{2}}
 =e^{-\frac{L}{2}}.
\]
The function $e^{-\frac{L}{2}}L^{n+\alpha}$ is bounded for
$L\ge1$; its derivative has the sign of
$n+\alpha-\frac{L}{2}$. Thus
\[
 \delta T^ne^{bT}
 =\frac{e^{-\frac{L}{2}}L^n}{(2b)^n}
 \le C L^{-\alpha},
 \qquad
 MT^{-\alpha}=M(2b)^\alpha L^{-\alpha}.
\]
Substitution into \eqref{eq:balance} establishes
\eqref{eq:stability-limit}:
\[
 \|f_1-f_2\|_{C^0(\overline\Omega)}
 \le C\left(\log\frac{1}{\delta}\right)^{-\alpha},
\]
where $C$ depends only on $\Omega,n,p,\alpha,M$.
\end{proof}

For the finite-amplitude estimate, we compare $\delta_R$ with
$\delta$. The boundary error in \eqref{eq:boundary-error}
contributes $\frac{C_M}{R}$ for each source, leading to an
additional $\frac{2C_M}{R}$ in the data discrepancy.

\begin{proof}[{\bf Proof of Corollary~\ref{cor:finite-amplitude}}]
Choose $R_M\ge1$ and $C_M>0$ so that
\eqref{eq:boundary-error} holds whenever
$\|f\|_{C^\alpha(\overline\Omega)}\le M$ and $R\ge R_M$.
For $j=1,2$, write
\[
 E_{j,R}(e)
 =\Lambda_{f_j}(R\ell_e)-R(e\cdot\nu)-D_{f_j}(e).
\]
By \eqref{eq:boundary-error},
\[
 \sup_{|e|=1}
 \|E_{j,R}(e)\|_{C^0(\partial\Omega)}
 \le\frac{C_M}{R}.
\]
Subtracting the identities for the two sources cancels the affine
term:
\[
 \begin{aligned}
 D_{f_1}(e)-D_{f_2}(e)
 &=\Lambda_{f_1}(R\ell_e)-\Lambda_{f_2}(R\ell_e)\\
 &\quad-E_{1,R}(e)+E_{2,R}(e).
 \end{aligned}
\]
Taking norms and then the supremum over $e$, we find
\[
 \delta\le\delta_R+\frac{2C_M}{R}.
\]
Set
\[
 C_*=2C_M,
 \qquad
 \varepsilon_R=\delta_R+\frac{C_*}{R}.
\]
If $\delta=0$, then $f_1=f_2$ by Theorem~\ref{thm:stability},
and the estimate is immediate. Otherwise, the bound
$\varepsilon_R\le\delta_0$ ensures
\[
 0<\delta\le\varepsilon_R\le\delta_0.
\]
Since $t\mapsto\left(\log\frac{1}{t}\right)^{-\alpha}$
is increasing on $(0,1)$, then \eqref{eq:stability-limit} implies
the claimed estimate \eqref{eq:stability-finite}, namely,
\[
 \begin{aligned}
 \|f_1-f_2\|_{C^0(\overline\Omega)}
 &\le C\left(\log\frac{1}{\delta}\right)^{-\alpha} \le C\left(\log\frac{1}{\varepsilon_R}\right)^{-\alpha}.
 \end{aligned}
\]
This completes the proof of Corollary~\ref{cor:finite-amplitude}.
\end{proof}

\subsection{Optimality of logarithmic stability}\label{sec:optimality}

We now prove Theorem~\ref{thm:optimal-stability}.
Moment cancellation in a kernel expansion
has been used to produce exponential decay in inverse problems;
see \cite[Lemma~2.1]{RS18} for the fractional Laplacian.
Koch, R\"uland and Salo~\cite{KRS25} develop general instability
mechanisms based on smoothing; in the linear Hilbert space setting,
\cite[Proposition~A.6]{KRS25} relate exponential
singular value decay to logarithmic lower bounds.

Motivated by \cite{RS18, KRS25}, we choose sources with vanishing polynomial
moments and expand the fundamental solutions of $-L_e$.
We estimate the boundary corrections uniformly in $e$, producing
one sequence with exponentially small data in every direction. This direct construction yields a \(C^0\) error estimate with exponent \(\alpha\), matching the assumed \(C^\alpha\) regularity of the source.

We first establish the uniform decay estimate, then construct the
sources and prove the lower bound.

\begin{lemma}\label{lem:uniform-moment-decay}
There exist a ball $B_r(x_0)\Subset\Omega$ and constants
$C>0$ and $\theta\in(0,1)$, depending only on
$\Omega,n,p,\alpha$, with the following property.
If $m\ge1$ and $g\in C_c^\infty(B_r(x_0);\R)$ satisfy
\begin{equation}\label{eq:opt-vanishing-moments}
 \int_\Omega (y-x_0)^\beta g(y)\,dy=0,
 \qquad |\beta|<2m,
\end{equation}
then
\begin{equation}\label{eq:opt-uniform-decay}
 \sup_{e\in\mathbb S^{n-1}}
 \|D_g(e)\|_{C^0(\partial\Omega)}
 \le C\theta^m\|g\|_{L^1(\Omega)}.
\end{equation}
\end{lemma}

\begin{proof}
We first estimate a whole-space potential away from the source,
and then correct its boundary values using the inverse from
Lemma~\ref{lem:uniform-linear}.

\smallskip
\noindent\emph{Step 1: choose the source ball and the fundamental solution.}
Choose $x_0\in\Omega$ at which the distance to $\partial\Omega$
is maximal, and put
\begin{equation}\label{eq:opt-geometric-scales}
 \begin{gathered}
 d=\operatorname{dist}(x_0,\partial\Omega)>0,
 \qquad \rho=\frac{d}{4},\\
 \lambda=\min\{1,p-1\},\qquad
 \Lambda=\max\{1,p-1\},\qquad
 \kappa=\frac{\Lambda}{\lambda},\qquad
 r=\frac{\rho}{16\kappa}.
 \end{gathered}
\end{equation}
Fix $R_0>1+\sup_{x\in\overline\Omega}|x-x_0|$.
For $|e|=1$, set $J_e=A_e^{-1}$ and $s_e(z)=z\cdot J_ez$.
Noting that the eigenvalues of $A_e$ are $1$ and $p-1$, so
\begin{equation}\label{eq:opt-inverse-ellipticity}
 \frac{|z|^2}{\Lambda}\le s_e(z)\le\frac{|z|^2}{\lambda},
 \qquad \|J_e\|\le\frac{1}{\lambda},
 \qquad \det A_e=p-1.
\end{equation}
Writing $\sigma_{n-1}=|\mathbb S^{n-1}|$, we define
\begin{equation}\label{eq:opt-fundamental-solution}
 \Gamma_e(z)=
 \begin{cases}
 \displaystyle
 \frac{s_e(z)^{\frac{2-n}{2}}}
 {(n-2)\sigma_{n-1}\sqrt{\det A_e}},& n\ge3,\\[2mm]
 \displaystyle
 -\frac{1}{4\pi\sqrt{\det A_e}}\log s_e(z),& n=2.
 \end{cases}
\end{equation}
These locally integrable functions satisfy
$-L_e\Gamma_e=\delta_0$ in the sense of distributions, where
$\delta_0$ is the Dirac mass at the origin.
Indeed, for $A_e$ equal to the identity, the functions in
\eqref{eq:opt-fundamental-solution} are harmonic away from zero,
and their outward flux satisfies
$-\int_{\partial B_\varepsilon}\partial_\nu\Gamma_e\,dS=1$.
Integration by parts outside $B_\varepsilon$, followed by
$\varepsilon\to0$, gives $-\Delta\Gamma_e=\delta_0$:
the term containing $\Gamma_e\partial_\nu\varphi$ tends to zero
for every smooth test function $\varphi$, and the flux term tends
to $\varphi(0)$. The change of variables $z=A_e^{\frac{1}{2}}\xi$
then gives the stated identity for general $A_e$, including the
factor $\frac{1}{\sqrt{\det A_e}}$ in
\eqref{eq:opt-fundamental-solution}.

Extend $g$ by zero outside $\Omega$ and set
\begin{equation}\label{eq:opt-newton-potential}
 V_e(x)=\int_\Omega\Gamma_e(x-y)g(y)\,dy,
 \qquad -L_eV_e=g\quad\text{in }\R^n.
\end{equation}
Here $V_e\in C^\infty(\R^n)$: derivatives can be moved to the
compactly supported smooth function $g$ in the convolution with
the locally integrable kernel $\Gamma_e$.
Convolving $-L_e\Gamma_e=\delta_0$ with $g$ proves the equation
in \eqref{eq:opt-newton-potential}, first distributionally and
then pointwise.

\smallskip
\noindent
\emph{Step 2: expand the kernel and estimate its remainder.}
For $z=x-x_0$ and $v=y-x_0$, write
\begin{equation}\label{eq:opt-kernel-expansion-variable}
 s_e(z-v)=s_e(z)(1+\eta_e(z,v)),
 \qquad
 \eta_e(z,v)=
 \frac{-2z\cdot J_ev+v\cdot J_ev}{s_e(z)}.
\end{equation}
We use this identity when $\rho\le|z|\le2R_0$ and $|v|\le r$.
Equations~\eqref{eq:opt-geometric-scales} and
\eqref{eq:opt-inverse-ellipticity} give
\begin{equation}\label{eq:opt-expansion-smallness}
 |\eta_e(z,v)|
 \le\kappa\left(\frac{2|v|}{|z|}
                 +\frac{|v|^2}{|z|^2}\right)
 \le\frac{1}{8}+\frac{1}{256\kappa}<\frac{1}{4}.
\end{equation}
Moreover, differentiating the quotient in
\eqref{eq:opt-kernel-expansion-variable} yields
\begin{equation}\label{eq:opt-expansion-derivatives}
 \sup_{\substack{|e|=1,\ \rho\le|z|\le2R_0\\|v|\le r}}
 |D_z^\gamma\eta_e(z,v)|\le C,
 \qquad 1\le|\gamma|\le3.
\end{equation}
Indeed, its numerator and its derivatives are uniformly bounded
on this set, while $s_e(z)\ge\frac{\rho^2}{\Lambda}$;
the derivatives of the quadratic polynomial $s_e$ are also
uniformly bounded by \eqref{eq:opt-inverse-ellipticity}.

For $n\ge3$, let $a=\frac{2-n}{2}$ and write
$(1+t)^a=\sum_{j=0}^\infty b_jt^j$ for $|t|<1$.
The coefficients satisfy
$b_0=1$ and $b_{j+1}=\frac{a-j}{j+1}b_j$.
This recurrence gives $|b_j|\le C_n2^j$, since the ratio
$\frac{|a-j|}{j+1}$ is at most $2$ for all sufficiently large $j$.
For $n=2$, use
$\log(1+t)=\sum_{j=1}^\infty\frac{(-1)^{j+1}}{j}t^j$,
whose coefficients satisfy the same bound.
Accordingly, define
\begin{equation}\label{eq:opt-kernel-polynomial}
 T_{e,m}(z,v)=
 \begin{cases}
 \displaystyle
 \frac{s_e(z)^a}{(n-2)\sigma_{n-1}\sqrt{\det A_e}}
 \sum_{j=0}^{m-1}b_j\eta_e(z,v)^j,& n\ge3,\\[3mm]
 \displaystyle
 -\frac{1}{4\pi\sqrt{\det A_e}}
 \left(\log s_e(z)+
       \sum_{j=1}^{m-1}\frac{(-1)^{j+1}}{j}\eta_e(z,v)^j\right),
 & n=2.
 \end{cases}
\end{equation}
An empty sum is zero. Since $\eta_e(z,v)$ is a polynomial of
degree at most two in $v$, $T_{e,m}(z,v)$ has degree at most
$2m-2$ in $v$.

We also need uniform estimates after differentiating in $z$.
For $j\ge3$, the product and chain rules, together with
\eqref{eq:opt-expansion-smallness}--\eqref{eq:opt-expansion-derivatives},
give
\begin{equation}\label{eq:opt-powers-derivatives}
 \begin{aligned}
 |D_z(\eta_e^j)|
 &\le Cj4^{1-j},\\
 |D_z^2(\eta_e^j)|
 &\le C\bigl(j(j-1)4^{2-j}+j4^{1-j}\bigr),\\
 |D_z^3(\eta_e^j)|
 &\le C\bigl(j(j-1)(j-2)4^{3-j}
             +j(j-1)4^{2-j}+j4^{1-j}\bigr).
 \end{aligned}
\end{equation}
For $j=0,1,2$ the same uniform bound follows by direct
differentiation. Including the zeroth derivative, we therefore
obtain
\begin{equation}\label{eq:opt-powers-common-bound}
 |D_z^\gamma(\eta_e^j)|
 \le C(j+1)^3 4^{-j},
 \quad j\ge0,\quad |\gamma|\le3.
\end{equation}
All derivatives up to order three of the prefactors in
\eqref{eq:opt-kernel-polynomial} are uniformly bounded on
$\rho\le|z|\le2R_0$, by \eqref{eq:opt-inverse-ellipticity}.
The coefficient bounds and \eqref{eq:opt-powers-common-bound}
justify termwise differentiation of the convergent series and give
\begin{equation}\label{eq:opt-kernel-remainder}
 \begin{aligned}
 \sup_{\substack{|e|=1,\ \rho\le|z|\le2R_0\\|v|\le r}}
 \bigl|D_z^\gamma
       \bigl(\Gamma_e(z-v)-T_{e,m}(z,v)\bigr)\bigr|
 &\le C\sum_{j=m}^\infty(j+1)^3 2^{-j}   \\
 &\le C(m+1)^3 2^{-m}
 \le C\theta^m,\quad |\gamma|\le3,
 \end{aligned}
\end{equation}
where $\theta=\frac{3}{4}$.
For the second inequality, set $j=m+k$ and use
$(m+k+1)^3\le(m+1)^3(k+1)^3$; the last follows because
$(m+1)^3(\frac{2}{3})^m$ is bounded.

For each fixed $z$, $T_{e,m}(z,v)$ is a linear combination of
the monomials $v^\beta$ with $|\beta|<2m$.
Thus \eqref{eq:opt-vanishing-moments} implies
\begin{equation}\label{eq:opt-polynomial-cancellation}
 \int_\Omega T_{e,m}(z,y-x_0)g(y)\,dy=0.
\end{equation}
Subtracting \eqref{eq:opt-polynomial-cancellation} in
\eqref{eq:opt-newton-potential}, differentiating in $x$, and
using \eqref{eq:opt-kernel-remainder}, we obtain
\begin{equation}\label{eq:opt-potential-away-source}
 \sup_{\rho\le|x-x_0|\le2R_0}|D^\gamma V_e(x)|
 \le C\theta^m\|g\|_{L^1(\Omega)},
 \quad |\gamma|\le3,
\end{equation}
uniformly in $e$.

\smallskip
\noindent
\emph{Step 3: correct the boundary values.}
Choose a fixed $\chi\in C_c^\infty(B_{2R_0}(x_0))$ such that
$\chi=0$ on $B_\rho(x_0)$ and $\chi=1$ when
$2\rho\le|x-x_0|\le R_0$. By
\eqref{eq:opt-geometric-scales} and the choice of $R_0$,
$\chi=1$ in a neighborhood of $\partial\Omega$.
Set $B_e=\chi V_e$. The product rule and
\eqref{eq:opt-potential-away-source} give a global estimate:
\begin{equation}\label{eq:opt-cutoff-estimate}
 \|B_e\|_{C^3(\R^n)}
 +\|B_e\|_{C^{2,\alpha}(\R^n)}
 \le C\theta^m\|g\|_{L^1(\Omega)}.
\end{equation}
To justify the H\"older estimate, apply the mean value theorem
to $D^\gamma B_e$ on the segment joining any two points of
$\R^n$ when their distance is at most one, and use twice its
supremum norm when the distance is larger than one, for
$|\gamma|=2$. Thus \eqref{eq:opt-cutoff-estimate} does not
require convexity of $\Omega$.

Using $P_e$ from Lemma~\ref{lem:uniform-linear}, define
\begin{equation}\label{eq:opt-boundary-correction}
 H_e=B_e+P_e(L_eB_e),
 \qquad w_e=V_e-H_e\quad\text{in }\Omega.
\end{equation}
Since $-L_eP_e(L_eB_e)=L_eB_e$, equations
\eqref{eq:opt-newton-potential} and
\eqref{eq:opt-boundary-correction} imply
\begin{equation}\label{eq:opt-corrected-equations}
 -L_eH_e=0,\qquad H_e|_{\partial\Omega}=V_e|_{\partial\Omega},
 \qquad
 -L_ew_e=g,\qquad w_e|_{\partial\Omega}=0.
\end{equation}
Here all functions belong to $C^{2,\alpha}(\overline\Omega)$.
By uniqueness in Lemma~\ref{lem:uniform-linear},
\eqref{eq:opt-corrected-equations} identifies $w_e$ with the
solution in \eqref{eq:moment-linear-problem} for the source $g$.
Moreover, $B_e=V_e$ near the boundary, so
\eqref{eq:opt-boundary-correction} gives
\begin{equation}\label{eq:opt-normal-data-correction}
 D_g(e)=-\left.\partial_\nu P_e(L_eB_e)\right|_{\partial\Omega}.
\end{equation}
Since the coefficients of $L_e$ are constant and bounded uniformly
in $e$, we have
$\|L_eB_e\|_{C^\alpha(\overline\Omega)}
\le C\|B_e\|_{C^{2,\alpha}(\overline\Omega)}$.
Finally, \eqref{eq:normal-trace-bound},
\eqref{Sec2:lemma1:bound}, and \eqref{eq:opt-cutoff-estimate}
yield
\begin{equation}\label{eq:opt-decay-conclusion}
 \begin{aligned}
 \|D_g(e)\|_{C^0(\partial\Omega)}
 &\le C_N\|P_e(L_eB_e)\|_{C^{2,\alpha}(\overline\Omega)}\\
 &\le C_NC_0\|L_eB_e\|_{C^\alpha(\overline\Omega)}\\
 &\le C\|B_e\|_{C^{2,\alpha}(\R^n)}
 \le C\theta^m\|g\|_{L^1(\Omega)}.
 \end{aligned}
\end{equation}
All constants are independent of $e,m,g$; taking the supremum
in \eqref{eq:opt-decay-conclusion} proves
\eqref{eq:opt-uniform-decay}.
\end{proof}

The next lemma constructs sources with many vanishing moments while
preserving the size allowed by the H\"older bound.

\begin{lemma}\label{lem:moment-cancelling-sources}
Fix $\overline{B_r(x_0)}\subset\Omega$ and $M>0$.
There are a constant $c_*>0$ and real functions
$g_m\in C_c^\infty(B_r(x_0))$, $m\ge1$, such that
\begin{equation}\label{eq:optimal-source-properties}
 \begin{gathered}
 \int_\Omega (x-x_0)^\beta g_m(x)\,dx=0
       \qquad (|\beta|<2m),\\
 \|g_m\|_{C^\alpha(\overline\Omega)}\le M,
 \qquad
 \|g_m\|_{C^0(\overline\Omega)}\ge c_*M m^{-\alpha}.
 \end{gathered}
\end{equation}
The constant $c_*$ depends only on $n,\alpha,r$, and all the
functions are supported in one fixed compact subset of $B_r(x_0)$.
\end{lemma}

\begin{proof}
Set $a=\frac{r}{2\sqrt n}$ and
$Q=x_0+(-a,a)^n$, so that $\overline Q\subset B_r(x_0)$.
Fix $\phi\in C_c^\infty(B_1(0);\R)$ with
$0\le\phi\le1$ and $\phi(0)=1$.
For $m\ge1$, define
\begin{equation}\label{eq:optimal-grid}
 \begin{gathered}
 h_m=\frac{2a}{2m+1},\qquad
 r_m=\frac{h_m}{4}=\frac{a}{2(2m+1)},\qquad
 J_m=\{0,\ldots,2m\}^n,\\
 x_{m,j}=x_0+
 \left(-a+\left(j_i+\frac{1}{2}\right)h_m\right)_{i=1}^n,
 \qquad
 \phi_{m,j}(x)=\phi\left(\frac{x-x_{m,j}}{r_m}\right).
 \end{gathered}
\end{equation}
Each center in \eqref{eq:optimal-grid} is at distance at least
$\frac{h_m}{2}$ from $\partial Q$, and distinct centers are
separated by at least $h_m$.
Thus the balls $B_{r_m}(x_{m,j})$ lie in $Q$ and their closures
are separated by at least $2r_m$.

The space $\Pi_{2m-1}$ of polynomials of total degree less than
$2m$ has dimension
\begin{equation}\label{eq:optimal-moment-count}
 d_m=\binom{n+2m-1}{n}\le(2m)^n<(2m+1)^n=|J_m|.
\end{equation}
The first inequality holds because each multi-index with
$|\beta|<2m$ belongs to $\{0,\ldots,2m-1\}^n$.
Consider the real matrix
\begin{equation}\label{eq:optimal-moment-matrix}
 \mathsf A^{(m)}_{\beta j}
 =\int_\Omega (x-x_0)^\beta\phi_{m,j}(x)\,dx,
 \qquad |\beta|<2m,\quad j\in J_m.
\end{equation}
By \eqref{eq:optimal-moment-count}, this matrix has a nonzero
real null vector. Normalize it to obtain coefficients $c_{m,j}$
such that
\begin{equation}\label{eq:optimal-null-vector}
 \mathsf A^{(m)}c_m=0,
 \qquad \max_{j\in J_m}|c_{m,j}|=1.
\end{equation}
For a constant $a_0>0$ to be chosen, set
\begin{equation}\label{eq:optimal-source-definition}
 g_m(x)=a_0r_m^\alpha
              \sum_{j\in J_m}c_{m,j}\phi_{m,j}(x).
\end{equation}
Equations~\eqref{eq:optimal-moment-matrix}--\eqref{eq:optimal-source-definition}
imply the moment identities in \eqref{eq:optimal-source-properties}.
They also show that $g_m$ is real and smooth, with support contained
in $\overline Q$.

Regard these functions as defined on $\R^n$.
The disjoint supports, the normalization in
\eqref{eq:optimal-null-vector}, and $\phi(0)=1$ imply
\begin{equation}\label{eq:optimal-bump-norms}
 \|g_m\|_{L^\infty(\R^n)}=a_0r_m^\alpha,
 \qquad
 \|\nabla g_m\|_{L^\infty(\R^n)}
       \le a_0r_m^{\alpha-1}\|\nabla\phi\|_{L^\infty(\R^n)}.
\end{equation}
Consequently, for any $x,y\in\R^n$, including points in different
bumps,
\begin{equation}\label{eq:optimal-holder-difference}
 |g_m(x)-g_m(y)|
 \le a_0\min\left\{
 r_m^{\alpha-1}\|\nabla\phi\|_\infty|x-y|,
 2r_m^\alpha\right\}.
\end{equation}
For $0<|x-y|\le r_m$, divide the first bound in
\eqref{eq:optimal-holder-difference} by $|x-y|^\alpha$.
The resulting factor
$\left(\frac{|x-y|}{r_m}\right)^{1-\alpha}$ is at most one.
For $|x-y|\ge r_m$, the second bound instead has the factor
$\left(\frac{r_m}{|x-y|}\right)^\alpha\le1$.
Thus
\begin{equation}\label{eq:optimal-holder-bound}
 [g_m]_{C^\alpha(\R^n)}
 \le a_0\max\{\|\nabla\phi\|_\infty,2\}.
\end{equation}
Define
\begin{equation}\label{eq:optimal-amplitude}
 C_\phi=\left(\frac{a}{6}\right)^\alpha
             +\max\{\|\nabla\phi\|_\infty,2\},
 \qquad a_0=\frac{M}{C_\phi}.
\end{equation}
Since $r_m\le\frac{a}{6}$, equations
\eqref{eq:optimal-bump-norms}, \eqref{eq:optimal-holder-bound},
and \eqref{eq:optimal-amplitude} ensure
$\|g_m\|_{C^\alpha(\overline\Omega)}\le M$.
On the other hand, \eqref{eq:optimal-grid} implies
$r_m\ge\frac{a}{6m}$ for $m\ge1$.
Together with \eqref{eq:optimal-bump-norms}, this proves the
remaining bound in \eqref{eq:optimal-source-properties}, with
$c_*=\frac{1}{C_\phi}\left(\frac{a}{6}\right)^\alpha$.
\end{proof}

With Lemmas~\ref{lem:uniform-moment-decay}
and~\ref{lem:moment-cancelling-sources}, we can now complete
the proof of Theorem~\ref{thm:optimal-stability}.

\begin{proof}[{\bf Proof of Theorem~\ref{thm:optimal-stability}}]
Let $\delta_0>0$ be the threshold in Theorem~\ref{thm:stability}.
If $f_1,f_2\in\mathcal A_M$ and
$0<d(f_1,f_2)\le t\le\min\{\delta_0,e^{-1}\}$, that theorem
implies
\begin{equation}\label{eq:optimal-upper-bound}
 \|f_1-f_2\|_{C^0(\overline\Omega)}
 \le C\left(\log\frac{1}{d(f_1,f_2)}\right)^{-\alpha}
 \le C\left(\log\frac{1}{t}\right)^{-\alpha}.
\end{equation}
The second inequality uses
$\log\frac{1}{d(f_1,f_2)}\ge\log\frac{1}{t}>0$.
If $d(f_1,f_2)=0$, Theorem~\ref{thm:recovery} implies
$f_1=f_2$, so the same bound holds.
Taking the supremum in \eqref{eq:optimal-upper-bound}, as in
\eqref{eq:optimal-modulus-definition}, proves the upper bound
in \eqref{eq:optimal-two-sided-modulus}.

For the lower estimate, fix $x_0$ and a sufficiently small $r>0$
as in Lemma~\ref{lem:uniform-moment-decay}, and use the sources
from Lemma~\ref{lem:moment-cancelling-sources} in this ball.
The moment identities in \eqref{eq:optimal-source-properties}
and Lemma~\ref{lem:uniform-moment-decay} imply
\begin{equation}\label{eq:optimal-exponential-data}
 \begin{aligned}
 d(g_m,0)
 &\le C_{\rm dec}\theta^m\|g_m\|_{L^1(\Omega)}\\
 &\le C_{\rm d}M e^{-c_0m},
 \qquad c_0=-\log\theta>0.
 \end{aligned}
\end{equation}
Here $0<\theta<1$, and we have chosen
$C_{\rm d}\ge\max\{1,C_{\rm dec}|B_r(x_0)|\}$, using
$\|g_m\|_{L^1(\Omega)}\le |B_r(x_0)|M$.
These constants are independent of $m$.

Choose
\begin{equation}\label{eq:optimal-noise-threshold}
 0<t_*\le\min\{\delta_0,e^{-1},C_{\rm d}M e^{-c_0}\}.
\end{equation}
For any $0<t\le t_*$, set
\begin{equation}\label{eq:optimal-index-choice}
 m=\left\lceil\frac{1}{c_0}
                    \log\frac{C_{\rm d}M}{t}\right\rceil.
\end{equation}
Condition~\eqref{eq:optimal-noise-threshold} ensures that $m\ge1$.
Since $m\ge\frac{1}{c_0}\log\frac{C_{\rm d}M}{t}$,
\eqref{eq:optimal-exponential-data} implies
\begin{equation}\label{eq:optimal-admissible-pair}
 d(g_m,0)\le C_{\rm d}M e^{-c_0m}\le t.
\end{equation}
Both $g_m$ and $0$ belong to $\mathcal A_M$ by
\eqref{eq:optimal-source-properties}.
Thus \eqref{eq:optimal-modulus-definition} and
\eqref{eq:optimal-admissible-pair} imply
\begin{equation}\label{eq:optimal-lower-before-log}
 \begin{aligned}
 \omega_M(t)
 &\ge\|g_m\|_{C^0(\overline\Omega)}\ge c_*M m^{-\alpha}\\
 &\ge c_*M
       \left(1+\frac{1}{c_0}
                      \log\frac{C_{\rm d}M}{t}\right)^{-\alpha}.
 \end{aligned}
\end{equation}
The last inequality follows from the upper bound
$m\le1+\frac{1}{c_0}\log\frac{C_{\rm d}M}{t}$ in
\eqref{eq:optimal-index-choice}.
Since $\log\frac{1}{t}\ge1$, we also have
\begin{equation}\label{eq:optimal-log-comparison}
 1+\frac{1}{c_0}\log\frac{C_{\rm d}M}{t}
 \le C_{\log}\log\frac{1}{t},
 \qquad
 C_{\log}=1+\frac{1+|\log(C_{\rm d}M)|}{c_0}.
\end{equation}
Combining \eqref{eq:optimal-lower-before-log} and
\eqref{eq:optimal-log-comparison} proves the lower estimate in
\eqref{eq:optimal-two-sided-modulus}, with
$c=c_*M C_{\log}^{-\alpha}>0$.
All pairs used for the lower bound have the form $(g_m,0)$, with
real smooth sources supported in the fixed compact set $\overline Q$.
Together with \eqref{eq:optimal-upper-bound}, this completes the proof.
\end{proof}

\begin{remark}\label{rem:optimal-stability-scope}
The lower bound in \eqref{eq:optimal-two-sided-modulus} rules out a
uniform stability estimate with any modulus satisfying
\[
 \eta(t)=o\!\left(\left(\log\frac{1}{t}\right)^{-\alpha}\right)
 \quad\text{as }t \to 0.
\]
Indeed, for every $\varepsilon>0$ such a bound would imply
$\eta(s)\le\varepsilon
\left(\log\frac{1}{s}\right)^{-\alpha}
\le\varepsilon\left(\log\frac{1}{t}\right)^{-\alpha}$
whenever $0<s\le t$ is sufficiently small.
Taking the supremum over the pairs in
\eqref{eq:optimal-modulus-definition}, and using uniqueness for
zero data distance, would contradict its lower bound for
$\varepsilon<c$.

This optimality concerns the limiting data $D_f$ and the distance
\eqref{eq:optimal-data-distance}.
It does not establish optimality for the nonlinear measurements
at a fixed finite amplitude.
\end{remark}

\end{document}